\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Continuous lattices of invariant subspaces},pdfauthor={Tejasvi Singh Tomar}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cC}{\mathcal{C}}
\DeclareMathOperator{\Lat}{Lat}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\dist}{dist}
\newcommand{\ip}[2]{\langle #1, #2\rangle}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{question}[theorem]{Question}
\newtheorem{mainthm}{Theorem}

\newtheorem{maincor}[mainthm]{Corollary}
\numberwithin{equation}{section}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{Continuous lattices of invariant subspaces}
\author{Tejasvi Singh Tomar}
\date{}

\begin{document}

\begin{abstract}
For a bounded operator $T$ on a Banach space let $\Lat T$ be the lattice of its closed invariant subspaces. We prove that every continuous lattice with a countable basis and at least two elements, for instance the lattice of closed two-sided ideals of a nonzero separable $C^*$-algebra, is isomorphic to $\Lat T$ for an operator $T$ on $\ell^2$. The operator can be chosen so that $N'\ominus N$ is infinite-dimensional whenever $N\subsetneq N'$ in $\Lat T$, its spectrum is a prescribed nonempty compact connected subset of the plane, and the isomorphism is a homeomorphism from the lattice with the Lawson topology onto $\Lat T$ with the strong operator topology. Conversely, a meet-continuous lattice with a countable join-dense subset is continuous if it is isomorphic to $\Lat T$ for a bounded operator $T$ on a Banach space. So the lattice of open subsets of a nonempty separable metrizable space $S$ is isomorphic to such a lattice $\Lat T$ if and only if $S$ is locally compact, and there is a countable distributive complete lattice that is not isomorphic to any $\Lat T$. A completely distributive lattice with at least two elements is isomorphic to $\Lat T$ for an operator $T$ on $\ell^2$ if and only if it has a countable basis; the totally ordered sets that occur are, up to isomorphism, the compact subsets of the real line with at least two elements. The construction of the operators extends recent constructions for finite and for algebraic lattices.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $T$ be a bounded operator on a complex Banach space, and let $\Lat T$ be the lattice of its closed invariant subspaces, ordered by inclusion. The infimum of a subset of $\Lat T$ is its intersection, and the supremum is its closed span. Isomorphisms of lattices are order isomorphisms; they preserve arbitrary suprema and infima. Which complete lattices are isomorphic to $\Lat T$ for some operator $T$ on the separable Hilbert space $\ell^2$? For a long time only a few examples were known; see \cite{RR73}. Operators without nontrivial closed invariant subspaces were first constructed on Banach spaces, by Enflo \cite{Enf87} and Read \cite{Rea84}, and recently also on $\ell^2$ \cite{A5}. Liu and Guo \cite{LG26} developed this construction and proved that every finite lattice with at least two elements is isomorphic to $\Lat T$ for an operator $T$ on $\ell^2$. For infinite lattices, Liu, Guo and Deng \cite{LG26b} realized all algebraic lattices with at least two elements and countably many compact elements, and Yuan and Ren \cite{YR26} realized the inverse limits of all sequences of finite lattices with at least two elements whose connecting maps are order-preserving surjections that preserve $0$ and $1$. These limits include the lattices in \cite{LG26b}; see Section~\ref{sec:ex}. We show that all continuous lattices with a countable basis and at least two elements occur (Theorem~\ref{thmA}) and that, conversely, in a large class of lattices no others occur, even for operators on arbitrary Banach spaces (Theorem~\ref{thmE}).

Continuous lattices were introduced by Scott; they include the algebraic lattices. For elements $a,b$ of a complete lattice $L$ one says that $a$ is \emph{way below} $b$, and writes $a\ll b$, if every directed set $D\subseteq L$ with $b\le\sup D$ contains an element $d$ with $a\le d$; a set is \emph{directed} if it is nonempty and any two of its elements have an upper bound in it. For instance, $a\ll b$ in the interval $[0,1]$ if and only if $a<b$ or $a=0$, and for open subsets $U,V$ of a compact Hausdorff space $U\ll V$ if and only if the closure of $U$ is contained in $V$. The lattice $L$ is \emph{continuous} if every $b\in L$ is the supremum of the elements way below $b$. A \emph{basis} of $L$ is a set $B\subseteq L$ such that for every $b\in L$ the set $\{a\in B:a\ll b\}$ is directed with supremum $b$. An element $a$ with $a\ll a$ is called \emph{compact}, and the \emph{algebraic} lattices are the continuous lattices with a basis that consists of compact elements. The interval $[0,1]$, which is isomorphic to $\Lat T$ for the Volterra operator $T$, and the lattice of open subsets of $[0,1]$ are continuous but not algebraic, and the lattice of closed two-sided ideals of a $C^*$-algebra is always continuous. On a continuous lattice there is a compact Hausdorff topology that is determined by the order, the \emph{Lawson topology}; for $[0,1]$ it is the usual topology. A continuous lattice has a countable basis if and only if its Lawson topology is metrizable; see Section~\ref{sec:lattices} and Proposition~\ref{prop:converse}. The theory of continuous lattices is presented in \cite{GHKLMS}.

For an operator $T$ on a Hilbert space we identify a closed subspace with the orthogonal projection onto it, so that $\Lat T$ carries the strong operator topology. For $N\subsetneq N'$ in $\Lat T$ we call $N'\ominus N$ a \emph{gap} of $\Lat T$; here $N$ and $N'$ need not be adjacent.

\begin{mainthm}\label{thmA}
Let $L$ be a continuous lattice with a countable basis and at least two elements, and let $\Sigma\subset\C$ be nonempty, compact and connected. There are a bounded operator $T$ on $\ell^2$ with $\sigma(T)=\Sigma$ and an isomorphism $f\mapsto\HH_f$ of $L$ onto $\Lat T$ such that all gaps of $\Lat T$ are infinite-dimensional, that is, $\dim(\HH_f\ominus\HH_e)=\infty$ whenever $e<f$ in $L$. In addition, $T$ can be chosen such that every isomorphism of $L$ onto $\Lat T$ is a homeomorphism from $L$ with the Lawson topology onto $\Lat T$ with the strong operator topology.
\end{mainthm}

For $\Sigma=\{0\}$ the operator $T$ is quasinilpotent. Since $N\mapsto N^\perp$ is an order-reversing bijection from $\Lat T$ onto $\Lat T^*$, the theorem also realizes the duals of these lattices. If $\sigma(T)$ is disconnected, then the range and the kernel of a nontrivial Riesz projection, that is, of the projection that belongs to an open and closed subset of $\sigma(T)$, are complementary elements of $\Lat T$. So if $L$ has no complemented elements except $0$ and $1$, for instance if $L$ is a chain or the lattice of open subsets of a connected space, then a connected spectrum is necessary, and Theorem~\ref{thmA} gives all possible spectra.

The countable basis is necessary for the last statement of Theorem~\ref{thmA}: if some isomorphism of a continuous lattice $L$ onto $\Lat T$, with $T$ an operator on $\ell^2$, is a homeomorphism for these topologies, then $L$ has a countable basis (Proposition~\ref{prop:converse}). The last statement of Theorem~\ref{thmA} does not hold for every $T$ with $\Lat T$ isomorphic to $L$. For instance, let $L$ consist of $0$, $1$ and of countably many pairwise incomparable elements $a_1,a_2,\dots$. Then $a_k\to0$ in the Lawson topology. If $T$ is as in the last statement of Theorem~\ref{thmA}, then $\Lat T^*$ is also isomorphic to $L$, but its atoms converge to the identity.

For the existence of an isomorphism of $L$ onto $\Lat T$ a countable basis is not necessary. For instance, a lattice that consists of $0$, $1$ and of continuum many pairwise incomparable elements is algebraic and has no countable basis; it is isomorphic to $\Lat T$ for a scalar operator $T$ on $\C^2$ and, by \cite[Theorems~4 and~8]{YR26}, also for an operator $T$ on $\ell^2$ with infinite-dimensional gaps. For completely distributive lattices, however, the countable basis is necessary. Recall that a complete lattice is completely distributive if arbitrary infima distribute over arbitrary suprema; see Section~\ref{sec:cd}. Complete chains are examples, and so are the lattices of down-sets of ordered sets $Q$, that is, of the subsets of $Q$ that contain, with each element $q$, all $q'\le q$. Completely distributive lattices are continuous.

\begin{mainthm}\label{thmB}
Let $L$ be a completely distributive lattice with at least two elements. The following statements are equivalent.
\begin{enumerate}[label=(\roman*)]
\item $L$ is isomorphic to $\Lat T$ for a bounded operator $T$ on $\ell^2$.
\item There are a separable Banach space $X$ and a map $b\mapsto X_b$ from $L$ into the set of closed subspaces of $X$ such that $X_b\subseteq X_c$ if and only if $b\le c$.
\item $L$ has a countable basis.
\end{enumerate}
\end{mainthm}

So every set of at least two closed subspaces of a separable Banach space that is a completely distributive lattice with respect to inclusion is isomorphic to $\Lat T$ for a single operator $T$ on $\ell^2$. This applies, for instance, to the lattice of common closed invariant subspaces of a set of operators on a separable Banach space whenever this lattice is completely distributive. For commuting projections in place of the invariant subspaces of an operator, Arveson \cite[Section~3.4]{Arv74} characterized the complete distributive lattices that occur; see also \cite{Fro92}.

\begin{maincor}\label{corC}
A totally ordered set is isomorphic to $\Lat T$ for a bounded operator $T$ on $\ell^2$ if and only if it is isomorphic to a compact subset of $\R$ with at least two elements.
\end{maincor}

\begin{maincor}\label{corD}
\begin{enumerate}[label=(\alph*)]
\item For every separable $C^*$-algebra $A\ne0$ there is an operator $T$ on $\ell^2$ such that $\Lat T$ is isomorphic to the lattice of closed two-sided ideals of $A$.
\item For every nonempty second countable locally compact Hausdorff space $S$ there is an operator $T$ on $\ell^2$ such that $\Lat T$ is isomorphic to the lattice of open subsets of $S$ and $\Lat T^*$ is isomorphic to the lattice of closed subsets of $S$, both ordered by inclusion.
\end{enumerate}
\end{maincor}

For $S=[0,1]$ the closed subsets of $S$ thus index the invariant subspaces of a single operator on $\ell^2$; see also Remark~\ref{rem:cube}.

\subsection*{Necessary conditions}
Theorem~\ref{thmB} gives a necessary and sufficient condition for completely distributive lattices. The next theorem gives such a condition for another class, which contains the lattices of open subsets of all nonempty second countable spaces. By a \emph{complete lattice of closed subspaces} of a Banach space $X$ we mean a nonempty set of closed subspaces of $X$ that contains the intersection and the closed span of each of its nonempty subsets. An example is the set of all closed subspaces that are invariant under a given set of bounded operators on $X$. A complete lattice $L$ is \emph{meet-continuous} if $a\wedge\sup D=\sup_{d\in D}(a\wedge d)$ for all $a\in L$ and all directed sets $D\subseteq L$. Continuous lattices are meet-continuous, since $c\ll a\wedge\sup D$ implies that $c\le a$ and $c\le d$ for some $d\in D$. The lattice of open subsets of a topological space and complete Boolean algebras are also meet-continuous. A subset $U$ of $L$ is \emph{join-dense} if every element of $L$ is the supremum of a subset of $U$. For instance, a base of open sets is join-dense in the lattice of all open sets.

\begin{mainthm}\label{thmE}
Let $L$ be a meet-continuous lattice with at least two elements and with a countable join-dense subset. The following statements are equivalent.
\begin{enumerate}[label=(\roman*)]
\item $L$ is isomorphic to $\Lat T$ for a bounded operator $T$ on $\ell^2$.
\item $L$ is isomorphic to a complete lattice of closed subspaces of some Banach space.
\item $L$ is continuous.
\end{enumerate}
\end{mainthm}

So a lattice as in Theorem~\ref{thmE} that is not continuous is not isomorphic to $\Lat T$ for any bounded operator $T$ on any Banach space. In (ii) the Banach space need not be separable, and it may also be real (Remark~\ref{rem:complete}). For the lattices in Theorem~\ref{thmE} operators on Banach spaces thus give nothing that does not already occur on $\ell^2$; for other lattices this can fail (Proposition~\ref{prop:fan}(b)). A continuous lattice has a countable join-dense subset if and only if it has a countable basis (Lemma~\ref{lem:base}); hence in (i) the operator $T$ can be chosen with all the properties in Theorem~\ref{thmA}.

\begin{maincor}\label{corF}
\begin{enumerate}[label=(\alph*)]
\item Let $S$ be a nonempty Hausdorff space that is second countable, metrizable or locally compact. The lattice of open subsets of $S$ is isomorphic to $\Lat T$ for a bounded operator $T$ on $\ell^2$ if and only if $S$ is locally compact and second countable. If $S$ is second countable but not locally compact, then this lattice is not isomorphic to $\Lat T$ for any bounded operator $T$ on any Banach space.
\item A countable meet-continuous lattice with at least two elements is isomorphic to $\Lat T$ for a bounded operator $T$ on $\ell^2$ if and only if it is algebraic.
\item There is a countable distributive complete lattice that is not isomorphic to $\Lat T$ for any bounded operator $T$ on any Banach space.
\end{enumerate}
\end{maincor}

For instance, if $S$ is the set of rational numbers, the set of irrational numbers or an infinite-dimensional separable Banach space, with the usual topology, then the lattice of open subsets of $S$ is not isomorphic to $\Lat T$ for any bounded operator $T$ on any Banach space. In~(a) it is not enough to assume that $S$ is a nonempty Hausdorff space: there is a compact operator $T$ on $\ell^2$ such that $\Lat T$ is isomorphic to the lattice of open subsets of a countable Hausdorff space that is not locally compact (Proposition~\ref{prop:fan}(a)). An example for~(c) is the set of all maps $h:\{1,2,\dots\}\to\{1,2,\dots\}\cup\{\infty\}$ with $h(n)=\infty$ for all but finitely many $n$, ordered pointwise, together with an additional least element.

Section~\ref{sec:nec} contains further results about complete lattices of closed subspaces. For a nonempty Borel subset $S$ of a completely metrizable separable space the lattice of closed subsets of $S$ is isomorphic to a complete lattice of closed subspaces of a Banach space if and only if $S$ is completely metrizable, and of a reflexive Banach space if and only if $S$ is locally compact (Proposition~\ref{prop:closed}). There is a compact operator $T$ on $c_0$ such that $\Lat T$ is not isomorphic to a complete lattice of closed subspaces of any reflexive Banach space (Proposition~\ref{prop:fan}(b)). If a complete Boolean algebra is isomorphic to a complete lattice of closed subspaces of a separable Banach space, then it is a Maharam algebra, that is, it carries a strictly positive continuous submeasure (Theorem~\ref{thm:boolean}). For instance, the algebra of Borel subsets of $\R$ modulo meager sets is not isomorphic to a complete lattice of closed subspaces of any Banach space, while the algebra of Borel subsets of $\R$ modulo Lebesgue null sets is isomorphic to $\Lat T$ for an operator $T$ on $\ell^2$.

The proof that (ii) implies (iii) in Theorem~\ref{thmE} is short. If $b\in L$ is not the supremum of the elements way below $b$, then, since $L$ is meet-continuous and has a countable join-dense subset, there are increasing sequences $(a_{n,k})_k$, $n=1,2,\dots$, with supremum $b$ such that all infima $\inf_na_{n,f(n)}$ lie below a fixed element that is not above $b$. On the other hand, let $X_a$, $a\in L$, be the subspaces in (ii). A vector $x\in X_b$ can be approximated successively by vectors in $X_{a_{1,f(1)}}$, in $X_{a_{1,f(1)}\wedge a_{2,f(2)}}$ and so on, for a suitable $f$ and with an arbitrarily small total error; here the meet-continuity is used again. The limit lies in the intersection of all these spaces. So $X_b$ is contained in the closed span of the spaces $X_a$ with $a=\inf_na_{n,f(n)}$, which is a contradiction.

\subsection*{The proof of Theorem~\ref{thmA}}
The operator $T$ is a limit of operators $S_n$ on finite-dimensional spaces $E_n$. The space $E_n$ is the direct sum of finitely many subspaces, called blocks, which are far from being orthogonal to each other. They are invariant under $S_n$, and on each of them $S_n$ is nilpotent and cyclic, that is, similar to a single Jordan block. The blocks are indexed by elements $i\ne0$ of a countable basis $B$ of $L$, and $\HH_f$ is the closed span of the blocks with $i\le f$ of all spaces $E_n$. The next space $E_{n+1}$ contains many copies of $E_n$, and a vector $x\in E_n$ is identified with $2^{-1/2}(x,0,\dots,0,x)$, so it is distributed over the first and the last copy. The operator $S_{n+1}$ is close to an orthogonal sum of copies of $S_n$, but one of its powers distinguishes the copies. Four kinds of steps from $E_n$ to $E_{n+1}$ are repeated periodically.
\begin{itemize}
\item In a \emph{splitting step} the last copy of the block $i$ is brought close to a block $\varphi(i)$ with $\varphi(i)\ll i$.
\item In a \emph{graph step} the blocks are enlarged so that the block $i$ is almost contained in the span of the blocks $j\in J$ whenever $J$ is a finite set of indices with $i\le\sup J$. In the limit this implies that $\HH_{\sup J}$ is the closed span of the spaces $\HH_j$, $j\in J$.
\item A \emph{test step} provides lower bounds that exclude further invariant subspaces.
\item In a \emph{normal step} normal operators with spectrum in $\Sigma$ are added; in the limit this gives $\Sigma\subseteq\sigma(T)$.
\end{itemize}
The graph step and the test step are due to Liu and Guo \cite{LG26}, and the normal step is taken from \cite{Tom26b} and goes back to \cite{NK26}; these papers develop the method of \cite{A5}. The splitting step is new, and we explain its purpose. Suppose that $B$ is closed under finite suprema. Without splitting steps one obtains the lattice of ideals of $B$, that is, of the nonempty down-sets of $B$ that are closed under finite suprema. This lattice is algebraic. It is $L$ if $B$ consists of compact elements, which is the case treated in \cite{LG26b}, but in general it is larger: if $i\in B$ is not compact, then the closed span $\mathcal K$ of the blocks $j$ with $j\ll i$ is a proper subspace of $\HH_i$, although $i$ is the supremum of the elements $j\ll i$. The splitting steps remove this defect. Since the last copy of a vector $x$ of the block $i$ is close to the block $\varphi(i)$, the distance of $x$ from $\mathcal K$ is at most about $2^{-1/2}\|x\|$. This is done infinitely often, so in the limit $\dist(x,\mathcal K)\le2^{-1/2}\|x\|$ for all $x\in\HH_i$. For $x\in\HH_i$ orthogonal to $\mathcal K$ this gives $x=0$, and hence $\mathcal K=\HH_i$. On the other hand, the blocks must not sink too far in the lattice. This is controlled by lower bounds $\ell_n(i)\ll i$ that increase to $i$; see Lemma~\ref{lem:lower} and Section~\ref{sec:spaces}.

That $T$ has no further invariant subspaces is proved as follows. Suppose that $\mathcal N\in\Lat T$ is none of the spaces $\HH_f$, and let $\HH_e$ be the largest of them that is contained in $\mathcal N$. Choose $v\in\mathcal N\setminus\HH_e$ and a suitable $w\in\mathcal N^\perp$. Then $\ip{q(T)v}w=0$ for all polynomials $q$. On the other hand, a test step gives, for vectors $x,y$ of some $E_n$ near $v$ and $w$, an operator $U$ that acts on each block as a polynomial in $S_n$ and satisfies $\operatorname{Re}\ip{Ux}y\ge\varpi$ with a constant $\varpi>0$. Polynomials in the next operator $S_{n+1}$ can act on the first and on the last copy of $E_n$ like two prescribed operators of this kind (Proposition~\ref{prop:lift}). By averaging over the two copies the lower bound passes to all later spaces, and in the limit to polynomials in $T$, a contradiction. If $L$ is infinite, one has to find finitely many blocks to which the test step can be applied. Here we use that $L$ is continuous: for a vector $v\notin\HH_e$ there is a single element $a\not\le e$ such that, at all late stages, $a$ is way below the supremum of the indices of any blocks whose span comes close to $v$ (Lemma~\ref{lem:late}). A similar argument for algebraic lattices is in \cite{LG26b}.

Sections~\ref{sec:lattices}--\ref{sec:rest} contain the proof of Theorem~\ref{thmA}. Theorem~\ref{thmB} and Corollary~\ref{corC} are proved in Section~\ref{sec:cd}, Corollary~\ref{corD} in Section~\ref{sec:ex}, and Theorem~\ref{thmE} and Corollary~\ref{corF} in Section~\ref{sec:nec}. Section~\ref{sec:open} contains questions.

\subsection*{Relation to earlier work}
Several cases of Theorem~\ref{thmA} were known. For finite $L$ the theorem is contained in \cite[Theorem~4.1]{Tom26b}; for finite $L$ and $\Sigma=\{0\}$ it is the theorem of Liu and Guo \cite{LG26}. For algebraic $L$ the existence of $T$ with infinite-dimensional gaps is proved in \cite{LG26b}. There one matrix realizes the lattice on all spaces $\ell^p$, $1\le p<\infty$, and on $c_0$, and the closed invariant subspaces are the closures of the orbits; Theorem~\ref{thmA} does not contain this. For algebraic $L$ and $\Sigma=\{0\}$ the theorem is contained in \cite[Theorem~4]{YR26}, including the statement about the topology; see Section~\ref{sec:ex}. For $L=[0,1]$ and $\Sigma=\{0\}$ the Volterra operator has all properties in Theorem~\ref{thmA}. Apart from such classical examples, the prescribed spectrum for infinite $L$ and all statements for lattices that are not algebraic are new, as far as we know. A continuous lattice with a countable basis that is not algebraic is not isomorphic to any of the lattices in \cite{YR26} (Proposition~\ref{prop:YR}).

Several special cases of Theorem~\ref{thmB} and Corollary~\ref{corC} are known. Liu, Guo and Deng \cite{LG26b} proved that for an operator $T$ on a separable Banach space either $\Lat T$ has only countably many compact elements, or it contains $2^{\aleph_0}$ pairwise incomparable elements. So an algebraic chain with at least two elements is isomorphic to such a lattice $\Lat T$ if and only if it has at most countably many compact elements; in particular, all countable complete chains with at least two elements occur, and the chain $\omega_1+1$ does not. They also proved that the lattice of down-sets of a nonempty ordered set $Q$ is isomorphic to such a lattice $\Lat T$ if and only if $Q$ is countable. That a totally ordered set of the form $\Lat T$, with $T$ an operator on $\ell^2$, is isomorphic to a compact subset of $\R$ is well known from the theory of nests \cite{Dav88}. By Theorem~\ref{thmA} all chains in Corollary~\ref{corC} occur with infinite-dimensional gaps only and with any prescribed nonempty compact connected spectrum. For infinite algebraic chains with countably many compact elements it is also possible that all gaps between adjacent subspaces are one-dimensional \cite[Lemma~10.2]{Tom26}. A preprint of Z.~He \cite{He26}, which was removed from Zenodo, claims that every maximal nest on a separable infinite-dimensional Hilbert space is $\Lat T$ for a compact quasinilpotent operator $T$; this would give the same for all infinite chains in Corollary~\ref{corC}. Earlier results on chains are in \cite{Don57,HL80,BD84}.

The operators in Corollary~\ref{corF}(b) were constructed by Liu, Guo and Deng \cite{LG26b}. That no other countable meet-continuous lattices occur is new, as far as we know, and so are Theorem~\ref{thmE}, the other parts of Corollary~\ref{corF} and the main results of Section~\ref{sec:nec}. Earlier work on Boolean algebras of subspaces is described in Subsection~\ref{ss:boolean}.

The notion of a model, Lemma~\ref{lem:chain} except for part~(iii), Proposition~\ref{prop:lift} for a fixed index set and without the condition on $\Sigma$, the graph step, the test step, the recursion and the three steps in the proof of Proposition~\ref{prop:excl} are due to Liu and Guo \cite[Sections~2--9]{LG26}. This extends the construction in \cite{A5}, which contains a version of Lemma~\ref{lem:chain} for $u=-1$, $v=1$, the embedding of each space $E_n$ into the next one by means of the first and the last copy, and the averaging over these two copies. In \cite[Section~4]{Tom26b} they were combined with the normal blocks of \cite{NK26}, which give the prescribed spectrum; for the lattice with two elements prescribed spectra were obtained in \cite{CoolRmal} and \cite{NK26}. We use the version in \cite{Tom26b} and repeat the proofs, often word for word, to make the paper complete. New in comparison with \cite{LG26} and \cite{Tom26b} are Section~\ref{sec:lattices}, the splitting step, the growing index sets in Sections~\ref{sec:models} and~\ref{sec:steps}, Section~\ref{sec:spaces}, the choice of the test vectors in Section~\ref{sec:excl}, the statement about the topology, and Sections~\ref{sec:cd}--\ref{sec:nec}. Growing index sets occur, in a different arrangement, also in \cite{LG26b}. The manuscripts \cite{A5,CoolRmal,LG26,LG26b,NK26,YR26} and the author's preprints \cite{Tom26,Tom26b} have not been refereed; no result of these papers is used here without proof.

\subsection*{Conventions}
Operators are bounded and linear, and Hilbert spaces and Banach spaces are complex. Inner products are linear in the first variable. $N'\ominus N$ is the orthogonal complement of $N$ in $N'$. The symbol $1$ also denotes identity operators, and $T-\zeta$ stands for $T-\zeta1$. We write $\dot\sum$ for a direct sum of subspaces, whose summands need not be orthogonal.

\section{Continuous lattices}\label{sec:lattices}

\subsection{Definitions and basic facts}
We denote the least and the greatest element of a complete lattice $L$ by $0$ and $1$. The relation $\ll$, continuous lattices and their bases were defined in the introduction; the standard reference is \cite{GHKLMS}. We use the following facts, in which $L$ is continuous and $B$ is a basis of $L$.
\begin{enumerate}[label=(\roman*)]
\item\label{w1} $a\ll b$ implies $a\le b$; $a'\le a\ll b\le b'$ implies $a'\ll b'$; $0\ll b$; if $a\ll b$ and $a'\ll b$, then $a\vee a'\ll b$.
\item\label{w2} If $a\ll b$, there is $c\in B$ with $a\ll c\ll b$.
\item\label{w3} If $D$ is directed and $a\ll\sup D$, then $a\ll d$ for some $d\in D$.
\item\label{w4} If $a\ll b_1\vee\dots\vee b_r$, there are $a_s\in B$ with $a_s\ll b_s$, $1\le s\le r$, and $a\le a_1\vee\dots\vee a_r$.
\end{enumerate}
The facts in~\ref{w1} follow from the definition. By the interpolation property \cite[Section~I-1]{GHKLMS}, $a\ll b$ implies that there is $c'\in L$ with $a\ll c'\ll b$; then $c'\le c$ for some element $c$ of the directed set $\{c\in B:c\ll b\}$, and $a\ll c\ll b$. This is~\ref{w2}. For~\ref{w3} take $c$ with $a\ll c\ll\sup D$; then $c\le d$ for some $d\in D$. For~\ref{w4} note that the elements $a_1\vee\dots\vee a_r$ with $a_s\in B$, $a_s\ll b_s$ form a directed set with supremum $b_1\vee\dots\vee b_r$.

The \emph{Lawson topology} of the continuous lattice $L$ is the coarsest topology for which the sets $\{b\in L:a\ll b\}$ and $\{b\in L:a\not\le b\}$, $a\in L$, are open. It is compact and Hausdorff \cite[Section~III-1]{GHKLMS}. By~\ref{w2}, and since every element is the supremum of the elements of $B$ way below it, the sets in this definition with $a\in B$ already generate the topology. So it is metrizable if $B$ is countable. We shall use three more facts.
\begin{enumerate}[label=(\roman*),resume]
\item\label{w5} In the Lawson topology monotone nets converge to their suprema and infima.
\item\label{w6} The order $\{(b,c)\in L\times L:b\le c\}$ is closed.
\item\label{w7} The map $(b,c)\mapsto b\wedge c$ is continuous.
\end{enumerate}
For~\ref{w5} let $D$ be directed. If $a\ll\sup D$, then $a\ll d$ for some $d\in D$ by~\ref{w3}, and if $a\not\le\sup D$, then $a\not\le d$ for all $d\in D$. For infima of filtered sets the roles are exchanged. For~\ref{w6} note that $b\not\le c$ if and only if there is $a$ with $a\ll b$ and $a\not\le c$. For~\ref{w7} note that $a\ll b\wedge c$ if and only if there is $a'$ with $a\ll a'$, $a'\ll b$ and $a'\ll c$, by~\ref{w2}, and that $a\not\le b\wedge c$ if and only if $a\not\le b$ or $a\not\le c$.

The Lawson topology is used only in Sections~\ref{sec:rest} and~\ref{sec:ex}.

\subsection{Approximation from below}
In the rest of this section and in Sections~\ref{sec:models}--\ref{sec:excl}, $L$ is a continuous lattice with a countable basis $B$ and with at least two elements. The elements of $B\setminus\{0\}$ will be the indices of the blocks in our finite-dimensional models. The following lemma contains everything that we need to know about $L$ for the construction of the operator. It provides for each index $i$ an increasing sequence of elements $\ell_n(i)\ll i$ with supremum $i$. For $f\in L$ we control at the $n$-th stage of the construction only whether $\ell_n(i)\le f$, not whether $i\le f$. The elements $\varphi_n(i)$ are approximations of $i$ from below that are again indices.

\begin{lemma}\label{lem:lower}
There are nonempty finite sets $I_0\subseteq I_1\subseteq\cdots$ with $\bigcup_nI_n=B\setminus\{0\}$, maps $\ell_n:I_n\to L$ for $n\ge0$ and maps $\varphi_n:I_n\to I_{n+1}$ for $n\equiv0$ modulo $4$ with the following properties for all $n\ge0$ and $i\in I_n$.
\begin{enumerate}[label=(\alph*)]
\item $\ell_n(i)\ll i$, $\ell_n(i)\le\ell_{n+1}(i)$ and $\sup_{m\ge n}\ell_m(i)=i$.
\item If $n\equiv0$ modulo $4$, then $\varphi_n(i)\ll i$, $\ell_n(i)\le\ell_{n+1}(\varphi_n(i))$ and $\varphi_n(i)\le\ell_{n+1}(i)$.
\item If $n\equiv1$ modulo $4$, $\emptyset\ne J\subseteq I_n$ and $i\le\sup J$, then $\ell_n(i)\le\sup_{j\in J}\ell_{n+1}(j)$.
\item $|I_0|=1$, $|I_{n+1}|\le2|I_n|+1$, and $I_{n+1}=I_n$ if $n\not\equiv0$ modulo $4$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $1\ne0$ is the supremum of a subset of $B$, the set $B\setminus\{0\}$ is not empty. Let $b_0,b_1,\dots$ be an enumeration of it, with repetitions if it is finite. Let $I_0=\{b_0\}$ and $\ell_0(b_0)=0$. Suppose that $I_n$ and $\ell_n$ are given and that $\ell_n(i)\ll i$ for $i\in I_n$.

Let $n\equiv0$ modulo $4$, and let $i\in I_n$. Since $i\ne0$ is the supremum of the elements way below $i$, there is $a\ne0$ with $a\ll i$. Then $\ell_n(i)\vee a\ll i$, and by~\ref{w2} there is $\varphi_n(i)\in B$ with $\ell_n(i)\vee a\ll\varphi_n(i)\ll i$; in particular $\varphi_n(i)\ne0$. Let $I_{n+1}=I_n\cup\varphi_n(I_n)\cup\{b_{n/4}\}$. For $j\in I_{n+1}$ let $\ell_{n+1}(j)$ be the supremum of the finite set that consists of $0$, of the elements $\ell_n(i)$ with $i\in I_n$ and $\varphi_n(i)=j$ and, if $j\in I_n$, also of $\ell_n(j)$, of $\varphi_n(j)$ and of all $b_k$ with $k\le n$ and $b_k\ll j$. All these elements are way below $j$, so $\ell_{n+1}(j)\ll j$ by~\ref{w1}.

Let $n\equiv1$ modulo $4$ and $I_{n+1}=I_n$. If $i$ and $J$ are as in (c), then $\ell_n(i)\ll i\le\sup J$, and by~\ref{w4} there are elements $a_j\ll j$, $j\in J$, with $\ell_n(i)\le\sup_{j\in J}a_j$. Choose such elements for each of the finitely many pairs $(i,J)$, and let $\ell_{n+1}(j)$ be the supremum of $\ell_n(j)$ and of all elements $a_j$ chosen for $j$. For all other $n$ let $I_{n+1}=I_n$ and $\ell_{n+1}=\ell_n$.

The statements (b)--(d) and the first two statements in (a) are clear. If $i\in B\setminus\{0\}$ and $b_k\ll i$, then $b_k\le\ell_{n+1}(i)$ for all $n\ge k$ with $n\equiv0$ modulo $4$ and $i\in I_n$. Since $i$ is the supremum of the $b_k$ with $b_k\ll i$, this gives the last statement in (a).
\end{proof}

We fix sets and maps as in Lemma~\ref{lem:lower}. For $f\in L$ and $n\ge0$ let
\begin{equation}\label{eq:Inf}
I_n(f)=\{i\in I_n:\ell_n(i)\le f\},\qquad I_n^{\le f}=\{i\in I_n:i\le f\}.
\end{equation}
Then $I_n^{\le f}\subseteq I_n(f)$, and Lemma~\ref{lem:lower} gives for $i\in I_n$:
\begin{gather}
i\in I_{n+1}(f)\ \Rightarrow\ i\in I_n(f);\label{eq:c1}\\
i\in I_m(f)\text{ for all }m\ge n\ \Rightarrow\ i\le f;\label{eq:c2}\\
n\equiv0:\quad\varphi_n(i)\in I_{n+1}(f)\ \Rightarrow\ i\in I_n(f),\qquad i\in I_{n+1}(f)\ \Rightarrow\ \varphi_n(i)\le f;\label{eq:c3}\\
n\equiv1:\quad i\le\sup J,\ \emptyset\ne J\subseteq I_{n+1}(f)\ \Rightarrow\ i\in I_n(f).\label{eq:c4}
\end{gather}

\section{Finite-dimensional models}\label{sec:models}

\subsection{Preparations}
Let $\Sigma\subset\C$ be nonempty, compact and connected. If Theorem~\ref{thmA} holds for $\Sigma$, then it holds for $\alpha\Sigma+\beta$, $\alpha,\beta\in\C$, $\alpha\ne0$, with $\alpha T+\beta$ in place of $T$. Choose $z_0\in\C$ with $\Sigma\ne\{z_0\}$ and a point of $\Sigma$ with the largest distance from $z_0$. By an affine change of the variable we may assume that this point is $0$ and that $\Sigma\subseteq\{|z|\le1/8\}$. So from now on
\begin{equation}\label{eq:norm}
0\in\Sigma\subseteq\{|z|\le1/8\}\quad\text{and}\quad|z-z_0|\le|z_0|\text{ for all }z\in\Sigma,\ \text{with some }z_0\ne0 .
\end{equation}
For a polynomial $q(z)=\sum_jc_jz^j$ let $|q|_1=\sum_jj|c_j|$. Telescoping the powers gives
\begin{equation}\label{eq:price}
\|q(X)-q(Y)\|\le|q|_1\|X-Y\|\qquad(\|X\|,\|Y\|\le1).
\end{equation}
The next two lemmas, for a set $\Sigma$ with~\eqref{eq:norm}, are needed for the prescribed spectrum. If $\Sigma=\{0\}$, they are trivial: take $\tilde p=p$ and $N_0=V_0=0$. They correspond to \cite[Lemmas~4.1 and~3.3]{NK26} and are contained in \cite[Lemmas~4.2 and~4.3]{Tom26b}; the proof of the first one is simpler here.

\begin{lemma}\label{lem:small}
Let $\mathcal P$ be a bounded subset of a finite-dimensional space of polynomials $p$ with $p(0)=0$, let $n\ge1$ and $\varepsilon>0$. There is a constant $C$ such that for every $p\in\mathcal P$ there is a polynomial $\tilde p$ with $\tilde p\equiv p\pmod{z^n}$, $\sup_\Sigma|\tilde p|\le\varepsilon$ and $|\tilde p|_1\le C$.
\end{lemma}

\begin{proof}
Let $g(z)=1-z/(2z_0)=\frac12+\frac12(1-z/z_0)$. For $z\in\Sigma$ we have $|1-z/z_0|\le1$ by~\eqref{eq:norm}, so $|g(z)|\le1$, with equality only for $z=0$. For $j\ge1$ let $H_j=1-(1-g^j)^n$. Since $1-g^j$ vanishes at $0$, we have $H_j\equiv1\pmod{z^n}$, and $\tilde p=pH_j$ satisfies $\tilde p\equiv p\pmod{z^n}$ for all $p$. On $\Sigma$ we have $|H_j|\le1+2^n$, and $H_j\to0$ uniformly on $\Sigma\cap\{|z|\ge r\}$ for every $r>0$, as $j\to\infty$. There is $M\ge1$ with $|p(z)|\le M|z|$ for all $p\in\mathcal P$ and $|z|\le1/8$. Choose $r>0$ with $(1+2^n)Mr\le\varepsilon$ and then $j$ with $M|H_j|\le\varepsilon$ on $\Sigma\cap\{|z|\ge r\}$. Then $\sup_\Sigma|pH_j|\le\varepsilon$ for all $p\in\mathcal P$. Since $j$ does not depend on $p$, the numbers $|pH_j|_1$, $p\in\mathcal P$, are bounded.
\end{proof}

\begin{lemma}\label{lem:nil}
For every finite $\Xi\subseteq\Sigma$ and $\varepsilon>0$ there are a normal operator $N_0$ and a nilpotent operator $V_0$ on a finite-dimensional Hilbert space with $\|V_0-N_0\|<\varepsilon$ and $\Xi\subseteq\sigma(N_0)\subseteq\Sigma$.
\end{lemma}

This is a finite-dimensional version of the fact that a normal operator whose spectrum is connected and contains $0$ is a norm limit of nilpotent operators \cite{Her74}.

\begin{proof}
\emph{Step 1.} For every $\eta\in(0,1)$ there are $n$, a nilpotent $V$ and a self-adjoint $H$ on $\C^n$ with $\|V-H\|\le\eta$ and $\sigma(H)\subseteq[-\eta,1]$ such that every point of $[0,1]$ has distance at most $\eta$ from $\sigma(H)$. For $0<r<1$ let $l=\log\frac1{1-r}$ and
\[
g(z)=-\tfrac1l\log(1-rz)=\tfrac1l\sum_{k\ge1}\tfrac{r^k}kz^k .
\]
For $|z|=1$ we have $-\frac1l\log(1+r)\le\operatorname{Re}g(z)\le1$, with equality on the left at $z=-1$ and on the right at $z=1$, and $|\operatorname{Im}g(z)|\le\frac\pi{2l}$, because $1-rz$ lies in the right half-plane. Fix $r$ with $\frac{\pi}{2l}\le\eta$; then also $\frac1l\log(1+r)<\frac{\log2}l<\eta$. For a continuous $\varphi$ on the unit circle let $T_n(\varphi)$ be the compression of multiplication by $\varphi$ to
$\spn\{1,z,\dots,z^{n-1}\}\subset L^2$. Then $V=T_n(g)=g(T_n(z))$ is nilpotent since $g(0)=0$, $H=T_n(\operatorname{Re}g)$ is self-adjoint with $\sigma(H)\subseteq[-\eta,1]$, and $\|V-H\|=\|T_n(\operatorname{Im}g)\|\le\eta$. Write $\varphi=\operatorname{Re}g=\sum_kc_kz^k$; the series converges absolutely. For $|\zeta|=1$
and $u=n^{-1/2}\sum_{j<n}\zeta^jz^j$ the $i$-th coefficient of $T_n(\varphi)u-\varphi(\bar\zeta)u$ is $-n^{-1/2}\zeta^i\sum_{i-k\notin[0,n)}c_k\zeta^{-k}$, so
\[
\|T_n(\varphi)u-\varphi(\bar\zeta)u\|^2\le\frac1n\sum_{i=0}^{n-1}\Bigl(\sum_{k>i}|c_k|+\sum_{k>n-1-i}|c_{-k}|\Bigr)^2\longrightarrow0\qquad(n\to\infty)
\]
uniformly in $\zeta$. Since $H$ is self-adjoint and $\varphi$ takes all values in $[0,1]$ on the circle, the last claim holds for large $n$.

\emph{Step 2.} The union $\Omega$ of the open discs of radius $\varepsilon/16$ about the points of $\Sigma$ is open and connected, so there is a continuous $\gamma:[0,1]\to\Omega$ with $\gamma(0)=0$ that passes through all points of $\Xi=\{\zeta_1,\dots,\zeta_q\}$, say $\gamma(s_j)=\zeta_j$. Put $\gamma=0$ on $[-1,0]$ and choose a
polynomial $p$ with $p(0)=0$ and $|p-\gamma|\le\varepsilon/16$ on $[-1,1]$. Let $V,H$ be as in Step~1 with $\eta$ so small that $\|p(V)-p(H)\|<\varepsilon/4$ and $|p(s)-p(s')|\le\varepsilon/16$ for $s,s'\in[-1,1]$, $|s-s'|\le\eta$. Then $p(V)$ is nilpotent, $p(H)$ is normal, and its eigenvalues have distance at most $\varepsilon/8$ from
$\Sigma$. For each $j$ there is an eigenvalue $s$ of $H$ with $|s-s_j|\le\eta$, so $|p(s)-\zeta_j|\le\varepsilon/8$. On the orthogonal sum of $q$ copies (of one copy, if $\Xi=\emptyset$) let $V_0=p(V)\oplus\dots\oplus p(V)$, and let $N_0$ be obtained from $p(H)\oplus\dots\oplus p(H)$ by replacing, for an orthonormal basis of eigenvectors, one
eigenvalue in the $j$-th copy by $\zeta_j$ and all others by nearest points of $\Sigma$. Then $\|V_0-N_0\|<\varepsilon/4+\varepsilon/8$.
\end{proof}

A nilpotent operator $A$ on a $d$-dimensional space, $d\ge1$, is cyclic if and only if $A^{d-1}\ne0$; then there is $b$ such that $b,Ab,\dots,A^{d-1}b$ is a basis, and $\ker A^k=\ran A^{d-k}$ has dimension $k$ for $0\le k\le d$. In other words, $A$ is similar to a single Jordan block. Every nilpotent operator on a finite-dimensional Hilbert space is a limit of cyclic nilpotent operators: in an orthonormal basis in which it is strictly triangular, replace the zeros next to the diagonal by small nonzero numbers.

For a Hilbert space $F$ and $D\ge1$ let $F^D$ be the orthogonal sum of $D$ copies of $F$; its elements are written $\xi=(\xi_0,\dots,\xi_{D-1})$. For an operator $G$ on $F$ let $G^{\oplus D}=G\oplus\dots\oplus G$ on $F^D$. The next lemma is due to Liu and Guo \cite[Section~3]{LG26}, apart from (iii), and generalizes \cite[Lemma~3.2]{A5}; we use the version in \cite[Lemma~4.4]{Tom26b}. It says that a small perturbation $W$ of $D$ copies of $A$ can be chosen such that a power of $W$ distinguishes the copies.

\begin{lemma}\label{lem:chain}
Let $A$ be a cyclic nilpotent operator on a Hilbert space $F$ of dimension $d$, let $\tau>0$, $\|A\|+\tau<1$, and let $u,v\in\C$ with $|u|,|v|\le1$. For all sufficiently large $D$ there is an operator $Y$ on $F^D$ such that for all sufficiently small $\varsigma>0$ there is a cyclic nilpotent operator $W$ on $F^D$ with
\[
W^d=\varsigma Y,\qquad\|W-X\|<\tau,\qquad\|Y\|\le\|A\|+\tau,\qquad\|Y-Z\|\le2\tau,
\]
where $X=A^{\oplus D}$ and $Z=\diag(uA,0,\dots,0,vA)$. Moreover:
\begin{enumerate}[label=(\roman*)]
\item If $\nu\ge0$, $dD\ge2d^2+\nu$ and $\xi\in F^D$, $\xi_0\ne0$, then every vector $(0,\dots,0,x)$, $x\in F$, is of the form $q(W)\xi$ with $q\in z^{\nu}\C[z]$.
\item $(0,\dots,0,x)\in\ker W^{d^2}$ for all $x\in F$.
\item If $D\ge2d$, then $\xi_0=0$ for all $\xi\in\ker W^{d^2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
There is $D_0$ such that for every $D\ge D_0$ there are numbers $a_0,\dots,a_{D-1}$ with $a_0=u$, $a_{D-1}=v$, $|a_j|\le\tau$ for $0<j<D-1$, and
\begin{equation}\label{eq:cancel}
\prod_{j=0}^{D-1}(1-a_jz)\equiv1\pmod{z^d}.
\end{equation}
Indeed, start with $(1-uz)(1-vz)$. If a product $Q$ of such factors has the form $1+cz^k+O(z^{k+1})$, $k\ge1$, choose an integer $m>|c|/\tau^k$ and multiply $Q$ by $(1-\frac cmz^k)^m=1-cz^k+O(z^{k+1})$; the factors $1-\frac cmz^k$ are products of the $k$ factors $1-\alpha z$, $\alpha^k=c/m$, and $|\alpha|<\tau$. After the steps $k=1,\dots,d-1$, add factors with
$a_j=0$.

Let $(Y\xi)_j=a_jA\xi_j+\tau\xi_{j-1}$ with $\xi_{-1}=0$. Then $Y$ commutes with $X$, and the bounds for $\|Y\|$ and $\|Y-Z\|$ are clear. The operator $Y-a_jX$ maps vectors with $\xi_0=\dots=\xi_{j-1}=0$ to vectors with $\xi_0=\dots=\xi_j=0$. Hence $\prod_j(Y-a_jX)=0$. Expanding the product, the coefficient of $X^kY^{D-k}$ is the coefficient of $z^k$ in \eqref{eq:cancel}, and
$X^d=0$; so $Y^D=0$.

Let $b$ be cyclic for $A$ and $e_{rs}=X^rY^s(b,0,\dots,0)$ for $0\le r<d$, $0\le s<D$. The component of $e_{rs}$ with index $s$ is $\tau^sA^rb$ and those with larger index vanish, so the $e_{rs}$ form a basis. Let $We_{rs}=e_{r+1,s}$ for $r<d-1$ and $We_{d-1,s}=\varsigma e_{0,s+1}$, with $e_{0,D}=0$. Then $W$ is nilpotent and cyclic, $W^de_{rs}=\varsigma e_{r,s+1}=\varsigma Ye_{rs}$ (for
$s=D-1$ both sides are $0$), and $W\to X$ as $\varsigma\to0$, because $Xe_{d-1,s}=0$.

Note that $W^{kd}=\varsigma^kY^k$ for $k\ge0$, that $(Y^k\xi)_0=(uA)^k\xi_0$ and that $Y^k(0,\dots,0,x)=(0,\dots,0,(vA)^kx)$. For $k=d$ the last formula and $A^d=0$ give (ii). Since $W$ is cyclic, $\ker W^{d^2}=\ran W^{dD-d^2}=\ran Y^{D-d}$ for $D\ge d$. If $D\ge2d$, the first component of $Y^{D-d}\xi$ is $(uA)^{D-d}\xi_0=0$; this is (iii). For (i) let $\xi_0\ne0$. The elements of $\ran W^{d^2}=\ran Y^d$ have the first component $0$, so $\xi\notin\ran W^{d^2}$. Let $g$ be a cyclic vector of $W$. Then $\xi=W^jp(W)g$ with $j<d^2$ and a polynomial $p$ with $p(0)\ne0$. As $p(W)$ is invertible
with inverse in $\C[W]$, $\{q(W)\xi:q\in z^{\nu}\C[z]\}=\ran W^{j+\nu}\supseteq\ran W^{dD-d^2}=\ker W^{d^2}$, because $j+\nu\le dD-d^2$. Now (i) follows from (ii).
\end{proof}

\subsection{Models}\label{ss:models}
Models were introduced in \cite[Section~2]{LG26}. Let $I$ be a nonempty finite set. A \emph{model over $I$} consists of a finite-dimensional Hilbert space $E$, a decomposition $E=\dot\sum_{i\in I}A_i$ into a direct sum of subspaces of the same dimension $d>4|I|+2$, which need not be orthogonal, and an operator $S$ on $E$ with $\|S\|<1$ and $SA_i\subseteq A_i$ such that every $T_i=S|_{A_i}$ is nilpotent and cyclic. We call $A_i$ the \emph{block} with the index $i$. For $J\subseteq I$ let $E[J]=\sum_{i\in J}A_i$; so $E[\emptyset]=0$ and $E[I]=E$. For $x\in E$ let $x^{(i)}\in A_i$ be the components of $x$ with respect to the decomposition, and let $\kappa\ge1$ be the sum over $i\in I$ of the norms of the projections $x\mapsto x^{(i)}$. Finally let
\[
\mathcal W(E)=\{U\in\mathcal B(E):\|U\|\le1,\text{ and for each }i\in I\text{ there is }q_i\in z^{2|I|}\C[z]\text{ with }U|_{A_i}=q_i(T_i)\}.
\]
The notations $E[J]$ and $\mathcal W(E)$ suppress the blocks and the operator $S$. One can take $q_i=\sum_{l=2|I|}^{d-1}t_{l}z^l$, and the coefficients that occur for $U\in\mathcal W(E)$ are bounded, since $\mathcal W(E)$ is bounded and $T_i^{2|I|},\dots,T_i^{d-1}$ are linearly independent.

Let $D\ge2$ and let $R$ be a finite-dimensional Hilbert space, possibly $0$. We write the elements of $E'=E^D\oplus R$ as $x=(x_0,\dots,x_{D-1};x_R)$ and put
\begin{gather*}
\iota:E\to E',\quad \iota x=2^{-1/2}(x,0,\dots,0,x;0),\qquad\Delta(U,V)=\diag(U,0,\dots,0,V)\oplus0_R\in\mathcal B(E'),\\
\Lambda_\pm:E'\to E,\quad \Lambda_-x=\sqrt2\,x_0,\quad \Lambda_+x=\sqrt2\,x_{D-1}.
\end{gather*}
The map $\iota$ is an isometry with $\iota^*x=2^{-1/2}(x_0+x_{D-1})$, $\Lambda_\pm\iota=1$, and for $x,y\in E'$
\begin{gather}
\|\Lambda_-x\|^2+\|\Lambda_+x\|^2\le2\|x\|^2,\label{eq:energy}\\
\ip{\Delta(U,V)x}y=\tfrac12\bigl(\ip{U\Lambda_-x}{\Lambda_-y}+\ip{V\Lambda_+x}{\Lambda_+y}\bigr).\label{eq:average}
\end{gather}
The condition $d>4|I|+2$ is needed because the next model may have up to $2|I|+1$ blocks. The next proposition says that polynomials in the operator of the next model can act on the first and on the last copy of $E$ like two arbitrary elements of $\mathcal W(E)$, with coefficients that are bounded in advance and with small values on $\Sigma$. For a fixed index set and without the condition on $\Sigma$ it is contained in \cite[Section~4]{LG26}, and with this condition in \cite[Proposition~4.5]{Tom26b}.

\begin{proposition}\label{prop:lift}
Let a model $(E;(A_i)_{i\in I};S)$ and $\gamma,\delta,\varepsilon>0$ be given. There are $D\ge2d$ with $dD\ge2d^2+4|I|+2$, a model $(E^D;(A_i^D)_{i\in I};W)$ over $I$ with $\|W-S^{\oplus D}\|<\gamma$ whose blocks $W|_{A_i^D}$ are as in Lemma~\ref{lem:chain} with $A=T_i$, and numbers $\theta>0$ and $C$ such that the following holds. Let $I'\supseteq I$ be a finite set with $|I'|\le2|I|+1$, $R$ a finite-dimensional Hilbert space, $N$ a normal operator on $R$ with
$\sigma(N)\subseteq\Sigma$, and let $S'$ be the operator of a model over $I'$ on $E'=E^D\oplus R$ with $\|S'-W\oplus N\|<\theta$. Then for all $U,V\in\mathcal W(E)$ there is $q\in z^{2|I'|}\C[z]$ with
\begin{equation}\label{eq:lift}
|q|_1\le C,\quad\sup_\Sigma|q|\le\varepsilon,\quad q(S')\in\mathcal W(E'),\quad\|q(S')-\Delta(U,V)\|<\delta .
\end{equation}
\end{proposition}

\begin{proof}
We may assume $\delta\le1$. Put $\nu =2|I|$. An operator $G$ on $E^D$ that leaves each $A_i^D$ invariant has $\|G\|\le\kappa\max_i\|G|_{A_i^D}\|$, for every $D$. Assign to the $\nu$ pairs $\mathsf h=(i,\pm)$, $i\in I$, distinct numbers
$u_{\mathsf h}\in\{1,\frac12,\dots,\frac1{\nu}\}$. For $U,V\in\mathcal W(E)$ write $U|_{A_i}=\sum_{l=\nu}^{d-1}t_{l,(i,-)}T_i^l$ and $V|_{A_i}=\sum_{l=\nu}^{d-1}t_{l,(i,+)}T_i^l$, and let $a_{lr}$ be the coefficients of the polynomials
\[
\sum_{r=1}^{\nu}a_{lr}w^r=\sum_{\mathsf h}t_{l,\mathsf h}\frac w{u_{\mathsf h}}\prod_{\mathsf g\ne\mathsf h}\frac{w-u_{\mathsf g}}{u_{\mathsf h}-u_{\mathsf g}}\qquad(\nu\le l<d),
\]
which take the value $t_{l,\mathsf h}$ at $u_{\mathsf h}$ and vanish at $0$. The $t_{l,\mathsf h}$ and hence the $a_{lr}$ are bounded by constants that depend only on the given model.

Let $\tau>0$ be small. Lemma~\ref{lem:chain}, applied to every $T_i$ with $u=u_{(i,-)}$, $v=u_{(i,+)}$, gives a common $D\ge2d$ with $dD\ge2d^2+4|I|+2$ and then a common $\varsigma$; let $X_i,Y_i,Z_i,W_i$ be the operators on $A_i^D$ and let $W$ act as $W_i$ on $A_i^D$. Then $\|W-S^{\oplus D}\|\le\kappa\tau$, and for small $\tau$ this is less than $\gamma$ and $\|W\|<1$. Put
\[
q_0(z)=\sum_{l=\nu}^{d-1}\sum_{r=1}^{\nu}a_{lr}\varsigma^{-r}z^{l+(d-1)r}.
\]
Since $W_i^d=\varsigma Y_i$ and $l\ge \nu\ge r$, $\varsigma^{-r}W_i^{l+(d-1)r}=W_i^{l-r}Y_i^r$, and since $X_i,Y_i,Z_i,W_i$ are contractions, $\|W_i^{l-r}Y_i^r-X_i^{l-r}Z_i^r\|\le(l+r)\tau$. Moreover $X_i^{l-r}Z_i^r=\diag(u_{(i,-)}^rT_i^l,0,\dots,0,u_{(i,+)}^rT_i^l)$. So $\sum_{l,r}a_{lr}X_i^{l-r}Z_i^r$ is the restriction of $\diag(U,0,\dots,0,V)$ to $A_i^D$, and
\[
\|q_0(W)-\diag(U,0,\dots,0,V)\|\le\kappa\tau\sum_{l,r}|a_{lr}|(l+r)<\delta/8
\]
if $\tau$ is small, depending only on the given model and $\delta$. Fix $\tau$, $D$, $\varsigma$ and $W$ in this way.

The polynomials $q_0$, for all $U,V\in\mathcal W(E)$, form a bounded subset of a finite-dimensional space of polynomials. All their exponents are at least $\nu+d-1\ge4|I|+2\ge2|I'|$, since $d>4|I|+2$ and $|I'|\le2|I|+1$. By Lemma~\ref{lem:small} there are a constant $C$ and polynomials $\tilde q_0\equiv q_0\pmod{z^{dD}}$ with $|\tilde q_0|_1\le C$ and $\sup_\Sigma|\tilde q_0|\le\min(\varepsilon,\delta/8)$. As $dD\ge2|I'|$, $\tilde q_0\in z^{2|I'|}\C[z]$, and $\tilde q_0(W)=q_0(W)$ because
$W^{dD}=0$. Let $\theta>0$ with $C\theta<\delta/8$, and let $I',R,N,S'$ be as in the statement. Then $\|\tilde q_0(N)\|\le\delta/8$, so $\|\tilde q_0(W\oplus N)-\Delta(U,V)\|\le\delta/8$, and by~\eqref{eq:price} $\|\tilde q_0(S')-\Delta(U,V)\|<\delta/4$. In particular $\|\tilde q_0(S')\|\le1+\delta/4$. Let $q=\tilde q_0/(1+\delta/4)$. Then $\|q(S')\|\le1$,
$\|q(S')-\Delta(U,V)\|<\delta/2$, and~\eqref{eq:lift} follows.
\end{proof}

\section{Four kinds of extensions}\label{sec:steps}

Let $n\ge0$ and let $I=I_n$, $I'=I_{n+1}$ be the sets of Lemma~\ref{lem:lower}. Let $(E;(A_i)_{i\in I};S)$ be a model over $I$ and let $D$ and $W$ be as in Proposition~\ref{prop:lift}. We extend the model $(E^D;(A_i^D);W)$ to a model $(E';(A'_i)_{i\in I'};S')$ over $I'$ with $E'=E^D\oplus R$ in one of four ways, according to the residue of $n$ modulo $4$. The splitting steps ($n\equiv0$) will show that $\HH_f$ is the closed span of the blocks with indices $j\ll f$, the graph steps ($n\equiv1$) that suprema correspond to closed spans, the test steps ($n\equiv2$) that there are no further invariant subspaces, and the normal steps ($n\equiv3$) that $\Sigma\subseteq\sigma(T)$. In each case $S'$ is close to $W\oplus N$ with a normal operator $N$ on $R$, $\sigma(N)\subseteq\Sigma$, the blocks satisfy $A_i^D\subseteq A'_i$ and hence $\iota A_i\subseteq A_i'$ for $i\in I$, and there are operators $\Pi_f:E'\to E$, $f\in L$, with
\begin{equation}\label{eq:retr}
\Pi_f\iota=1,\qquad\Pi_fE'[I_{n+1}(f)]\subseteq E[I_n(f)].
\end{equation}
These operators will show that the invariant subspaces that we construct do not become too large. In three of the four cases $\Pi_f=\iota^*$, where $\iota^*x=2^{-1/2}(x_0+x_{D-1})$; in this case the first equation is clear.

We use the following remark several times. If an operator $S^0$ on $E'$ leaves every $A'_i$ invariant and is nilpotent there, then there are operators $S'$ arbitrarily close to $S^0$ that leave every $A'_i$ invariant and are nilpotent and cyclic there, because on each $A'_i$ the operator $S^0$ is a limit of cyclic nilpotent operators.

\subsection{Splitting step, \texorpdfstring{$n\equiv0$}{n = 0} modulo \texorpdfstring{$4$}{4}}\label{ss:split}
This step is new. (In \cite[Lemma~3.3]{YR26} whole vectors are moved close to blocks with other indices, and $\Lat T$ is totally disconnected.) It moves the last copy of each block $A_i$ close to the block with index $\varphi_n(i)\ll i$.

Let $0<\mu<1-\|W\|$ and $\varrho>0$. For $i\in I$ let $W_i=W|_{A_i^D}$ and $Q_i=\ker W_i^{d^2}$. By Lemma~\ref{lem:chain}, $Q_i$ contains all vectors $(0,\dots,0,x)$, $x\in A_i$, and $x_0=0$ for all $x\in Q_i$. The operator $W_i$ acts on the $d^2$-dimensional space $Q_i$ as a cyclic nilpotent operator. Let $F=\C^{d^2}$ and $K\mathbf e_l=s\mathbf e_{l+1}$, $K\mathbf e_{d^2-1}=0$ on the standard basis $\mathbf e_0,\dots,\mathbf e_{d^2-1}$ of $F$, where $0<s<\mu/2$. If $\mathbf b_i$ is a cyclic vector of $W_i|_{Q_i}$, then $\Phi_i\mathbf e_l=s^{-l}W_i^l\mathbf b_i$ defines a bijective linear map $\Phi_i:F\to Q_i$ with $W_i\Phi_i=\Phi_iK$. Choose $\eta>0$ with $\eta\|\Phi_i^{-1}\|\le\varrho$ for all $i\in I$.

Let $R$ be the orthogonal sum of copies $F_i$ of $F$, $i\in I$, and of spaces $G_j$, $j\in I'$, whose dimensions are determined below. For $h\in F$ let $(h)_{F_i}$ be the vector $h$ in the copy $F_i$. Let $A_j^D=0$ if $j\in I'\setminus I$, and for $j\in I'$ let
\[
A'_j=A_j^D+\sum_{i\in I,\ \varphi_n(i)=j}\{\Phi_ih+(\eta h)_{F_i}:h\in F\}+G_j .
\]
The map $(k,(h_i),(z_j))\mapsto k+\sum_i(\Phi_ih_i+(\eta h_i)_{F_i})+\sum_jz_j$, $z_j\in G_j$, from $E^D\oplus R$ to itself is bijective, because the component in $F_i$ determines $h_i$. So $E'=\dot\sum_{j\in I'}A'_j$, and we choose the dimensions of the spaces $G_j$ such that all $A'_j$ have dimension $dD+|I|d^2$. Let $K^R$ be the operator on $R$ that acts as $K$ on every $F_i$ and as $0$ on every $G_j$. Then $(W\oplus K^R)(\Phi_ih+(\eta h)_{F_i})=\Phi_iKh+(\eta Kh)_{F_i}$, so $W\oplus K^R$ leaves every $A'_j$ invariant and is nilpotent there, and its distance from $W\oplus0_R$ is less than $\mu/2$. By the remark above there is a model $(E';(A'_j)_{j\in I'};S')$ with $\|S'-W\oplus0_R\|<\mu$; its blocks have dimension larger than $4|I'|+2$, since $dD\ge2d^2$ and $4|I'|+2\le8|I|+6<2d+2$.

If $x\in Q_i$ and $h=\Phi_i^{-1}x$, then $\|(\eta h)_{F_i}\|\le\varrho\|x\|$. So
\begin{equation}\label{eq:splitprop}
\dist(x,A'_{\varphi_n(i)})\le\varrho\|x\|\qquad(i\in I,\ x\in Q_i),
\end{equation}
in particular for $x=(0,\dots,0,y;0)$ with $y\in A_i$. Since the vectors in $Q_i$ and in $R$ have first component $0$,
\begin{equation}\label{eq:firstcomp}
x\in E'[J],\ J\subseteq I'\quad\Longrightarrow\quad x_0\in E[J\cap I].
\end{equation}

Let $\Pi_f=\iota^*$ for all $f\in L$. To prove~\eqref{eq:retr}, let $j\in I_{n+1}(f)$. If $j\in I$, then $\iota^*A_j^D\subseteq A_j$ and $j\in I_n(f)$ by~\eqref{eq:c1}. If $\varphi_n(i)=j$, then $\iota^*(\Phi_ih+(\eta h)_{F_i})=\iota^*\Phi_ih\in A_i$ and $i\in I_n(f)$ by~\eqref{eq:c3}. And $\iota^*G_j=0$.

\subsection{Graph step, \texorpdfstring{$n\equiv1$}{n = 1} modulo \texorpdfstring{$4$}{4}}
This step follows \cite[Section~5]{LG26}, where relations $i\le b\vee c$ are treated. Relations $i\le\sup J$ with arbitrary finite sets $J$ are treated in \cite{LG26b}, with a different arrangement. Here $I'=I$. Let $\mu,\varrho,\beta>0$ and $\mu<1-\|W\|$. We construct a model $(E';(A'_i)_{i\in I};S')$ with $\|S'-W\oplus0_R\|<\mu$ and operators $\Pi_f$ with~\eqref{eq:retr} and $\|\Pi_f-\iota^*\|\le\beta$ such that
\begin{equation}\label{eq:column}
\begin{gathered}
\text{if }i\in I,\ \emptyset\ne J\subseteq I,\ i\le\sup J\text{ and }x\in A_i^D,\text{ then}\\
\text{there are }g_j\in A'_j,\ j\in J,\text{ with }\Bigl\|x-\sum_{j\in J}g_j\Bigr\|\le\varrho\|x\| .
\end{gathered}
\end{equation}
Let $\mathcal T$ be the set of all pairs $t=(i,J)$ as in~\eqref{eq:column}. For each $t=(i,J)\in\mathcal T$ fix an enumeration $J=\{j_1,\dots,j_r\}$, $r=|J|$, and let $p$ be the number of all pairs $(t,u)$ with $t=(i,J)\in\mathcal T$ and $1\le u\le|J|$. Let $m=dD$, $F=\C^m$, and define $K$ on $F$ as above, with $m$ in place of $d^2$ and $0<s<\mu/2$. For each $i\in I$ there is a bijective linear map $\Phi_i:F\to A_i^D$ with $W\Phi_i=\Phi_iK$. Such a map can be multiplied by a positive number; so we may assume that $\|\Phi_i\|\le\beta/p$ for all $i$. Then let $\eta\in(0,1)$ with $\eta\|\Phi_i^{-1}\|\le\varrho$ for all $i\in I$. Let $R$ be the orthogonal sum of copies $F_{t,u}$ of $F$, one for each of these pairs, and of spaces $G_j$, $j\in I$. For $t=(i,J)$ and $h\in F$ let $(h)_{t,u}$ be the vector $h$ in the copy $F_{t,u}$, and put
\[
\mathsf U_{t,1}(h)=\Phi_ih+(\eta_1h)_{t,1},\qquad\mathsf U_{t,u}(h)=-(h)_{t,u-1}+(\eta_uh)_{t,u}\quad(1<u\le r),
\]
where $\eta_u=1$ for $u<r$ and $\eta_r=\eta$. Then
\begin{equation}\label{eq:sumU}
\sum_{u=1}^r\mathsf U_{t,u}(h)=\Phi_ih+(\eta h)_{t,r}.
\end{equation}
For $j\in I$ let
\[
A'_j=A_j^D+\sum_{(t,u):\,j_u=j}\mathsf U_{t,u}(F)+G_j .
\]
The map $\bigl(k,(h_{t,u}),(z_j)\bigr)\mapsto k+\sum_{t,u}\mathsf U_{t,u}(h_{t,u})+\sum_jz_j$, $z_j\in G_j$, from $E^D\oplus R$ to itself is bijective: for each $t$ the components in $F_{t,r},F_{t,r-1},\dots,F_{t,1}$ determine successively $h_{t,r},\dots,h_{t,1}$, and then $k$ is determined. So $E'=\dot\sum_jA'_j$, and with suitable spaces $G_j$ all $A'_j$ have the same dimension. On $R$ let $K^R$ act as $K$ on every $F_{t,u}$ and as $0$ on every $G_j$. Since $W\Phi_i=\Phi_iK$, we have $(W\oplus K^R)\mathsf U_{t,u}(h)=\mathsf U_{t,u}(Kh)$. So $W\oplus K^R$ leaves every $A'_j$ invariant, is nilpotent there, and has distance less than $\mu/2$ from $W\oplus0_R$. As before, a small change gives a model $S'$. If $x\in A_i^D$, then~\eqref{eq:sumU} with $h=\Phi_i^{-1}x$ and $g_{j_u}=\mathsf U_{t,u}(h)$ gives~\eqref{eq:column}.

Let $f\in L$. For $t=(i,J)$ let $v=v(t,f)$ be the least $u$ with $j_u\notin I_{n+1}(f)$, and $v=0$ if there is no such $u$. Let $Q_f:E'\to E^D$ be the linear map that is the identity on $E^D$, maps $(h)_{t,u}$ to $-\Phi_ih$ for $1\le u<v$ and to $0$ for all other $u$, and vanishes on the spaces $G_j$. Let $\Pi_f=\iota^*Q_f$, where $\iota^*$ is restricted to $E^D$. Then $\Pi_f\iota=1$ and $\|\Pi_f-\iota^*\|\le\sum_{t,u}\|\Phi_i\|\le\beta$. To prove the second part of~\eqref{eq:retr}, let $j\in I_{n+1}(f)$. Then $j\in I_n(f)$ by~\eqref{eq:c1}, and $\Pi_fA_j^D\subseteq A_j$. Let $t=(i,J)$ and $j=j_u$. If $v=0$, then $J\subseteq I_{n+1}(f)$, so $i\in I_n(f)$ by~\eqref{eq:c4}, and $Q_f\mathsf U_{t,u}(h)$ is $\Phi_ih\in A_i^D$ for $u=1$ and $0$ for $u>1$. If $v\ge1$, then $u\ne v$. For $u<v$ we have $u<r$, $\eta_u=1$, and $Q_f\mathsf U_{t,u}(h)=\Phi_ih-\Phi_ih=0$. For $u>v$ both terms of $\mathsf U_{t,u}(h)$ are mapped to $0$. So $Q_fA'_j\subseteq E[I_n(f)]^D$, and $\iota^*$ maps this space into $E[I_n(f)]$.

\subsection{Test step, \texorpdfstring{$n\equiv2$}{n = 2} modulo \texorpdfstring{$4$}{4}}
Here $I'=I$, $R=0$, $E'=E^D$, $A'_i=A_i^D$, $S'=W$, $N=0$ and $\Pi_f=\iota^*$. Then~\eqref{eq:retr} follows from~\eqref{eq:c1}. This step follows \cite[Section~6]{LG26}, with a different choice of the test vectors. It provides a lower bound for certain numbers $\operatorname{Re}\ip{Ux}y$, $U\in\mathcal W(E')$. We formulate it for a model $(E;(A_i)_{i\in I};S)$ that has been obtained by a graph step from a model $(\hat E;(\hat A_i)_{i\in I};\hat S)$ over the same set $I=I_{n-1}=I_n$, and we regard $\hat E$ as a subspace of $E$ by means of the isometry $\iota$ for this step; so $\hat A_i\subseteq A_i$.

For $\tau\in(0,1]$ and $a\in I$ let $\mathcal D_a(\tau)$ be the set of all pairs $(z,w)\in E\times E$ with the following two properties. By the first one, $a$ is way below the supremum of the indices of any blocks whose span contains $z$. So by the graph step the vector $g$ in (T2) is almost contained in the span of these blocks, and by (T2) at least one of them is not orthogonal to $w$.
\begin{enumerate}[label=(T\arabic*)]
\item $\dist(z,E[I_n(f)])\ge\tau$ for all $f\in L$ with $a\not\ll f$.
\item $\|w\|\le1/\tau$, and there is a unit vector $g\in\hat A_a$ with $|\ip gw|\ge\tau$.
\end{enumerate}

\begin{lemma}\label{lem:detect}
Suppose that $\tau\in(0,1]$ and that~\eqref{eq:column} holds with $\varrho\le\tau^2/2$ for the step from $\hat E$ to $E$. Then there is $\varpi>0$ such that for all $x,y\in E'$ with $\|x\|,\|y\|\le1/\tau$ and $(\Lambda_-x,\Lambda_+y)\in\bigcup_{a\in I}\mathcal D_a(\tau)$ there is $U\in\mathcal W(E')$ with $\operatorname{Re}\ip{Ux}y\ge\varpi$.
\end{lemma}

\begin{proof}
Let $(x,y)$ be such a pair, $z=\Lambda_-x$, $w=\Lambda_+y$ and $(z,w)\in\mathcal D_a(\tau)$. Let $J$ be the set of all $j\in I$ with $z^{(j)}\ne0$, and $f=\sup J$. Then $J\subseteq I_n(f)$, so $z\in E[I_n(f)]$, and (T1) shows that $a\ll f$. Hence $a\le\sup J$, and $J\ne\emptyset$ because $a\ne0$. Let $g$ be as in (T2). Then $g\in\hat A_a\subseteq\hat A_a^{\hat D}$, where $\hat E^{\hat D}$ is the space in the step from $\hat E$ to $E$, and~\eqref{eq:column} gives $g_j\in A_j$, $j\in J$, with $\|g-\sum_jg_j\|\le\tau^2/2$. So
\[
\Bigl|\sum_{j\in J}\ip{g_j}w\Bigr|\ge\tau-\frac{\tau^2}2\cdot\frac1\tau>0 ,
\]
and there is $j\in J$ with $w\notin A_j^\perp$. Since $z=\sqrt2x_0$ and $w=\sqrt2y_{D-1}$, the component $x^{(j)}\in A_j^D$ of $x$ has a nonzero first entry, and there is $g'\in A_j$ with $\ip{g'}{y_{D-1}}\ne0$. By Lemma~\ref{lem:chain}(i) there is $q\in z^{2|I|}\C[z]$ with $q(W|_{A_j^D})x^{(j)}=(0,\dots,0,g')$. Let $U_0$ act as $q(W|_{A_j^D})$ on $A_j^D$ and as $0$ on the other blocks. Then $\ip{U_0x}y=\ip{g'}{y_{D-1}}\ne0$, and a multiple $U$ of $U_0$ lies in $\mathcal W(E')$ and satisfies $\operatorname{Re}\ip{Ux}y>0$. For $(x',y')$ near $(x,y)$ we have $\operatorname{Re}\ip{Ux'}{y'}\ge\frac12\operatorname{Re}\ip{Ux}y$.

Each set $\mathcal D_a(\tau)$ is closed: (T1) is an intersection of closed conditions on $z$, and (T2) says that $\|w\|\le1/\tau$ and $\max_g|\ip gw|\ge\tau$, where $g$ runs through the compact unit sphere of $\hat A_a$; this maximum is a continuous function of $w$. So the pairs $(x,y)$ in the lemma form a compact set, finitely many operators $U$ suffice for all of them, and this gives $\varpi$.
\end{proof}

\subsection{Normal step, \texorpdfstring{$n\equiv3$}{n = 3} modulo \texorpdfstring{$4$}{4}}
This step gives the prescribed spectrum. It is taken from \cite[Subsection~4.4]{Tom26b} and follows \cite{NK26}. Here $I'=I$. Let $\Xi\subseteq\Sigma$ be finite and $0<\mu\le1-\max(\|W\|,\frac18)$. Let $N_0,V_0$ be as in Lemma~\ref{lem:nil} with $\varepsilon=\mu/2$, acting on $R_0$; let $R=\bigoplus_{i\in I}R_i$ be the orthogonal sum of copies of $R_0$ and $N=N_0^{\oplus I}$. Let $A'_i=A_i^D\oplus R_i$ and $\Pi_f=\iota^*$, which vanishes on $R$. Then~\eqref{eq:retr} follows from~\eqref{eq:c1}. The operator $W\oplus V_0^{\oplus I}$ is nilpotent on every $A'_i$, and its distance from $W\oplus N$ is less than $\mu/2$. So there is a model $(E';(A'_i)_{i\in I};S')$ with $\|S'-W\oplus N\|<\mu$; here $\|S'\|<1$ because $\|W\oplus N\|\le\max(\|W\|,\frac18)$. By the choice of $N_0$:
\begin{equation}\label{eq:mark}
\text{for every }\zeta\in\Xi\text{ there is a unit vector }g\in R\text{ with }Ng=\zeta g .
\end{equation}

\section{The operator}\label{sec:operator}

The recursion and the limit in this section follow \cite[Sections~7 and~8]{LG26} and \cite[Section~4]{Tom26b} closely.

\subsection{The recursion}\label{ss:rec}
Let $\tau_n=1/(n+1)$, and let $\Xi_n\subseteq\Sigma$ be finite sets such that every point of $\Sigma$ has distance at most $\tau_n$ from $\Xi_n$. We construct models $(E_n;(A_{i,n})_{i\in I_n};S_n)$ over the sets $I_n$ of Lemma~\ref{lem:lower}, with blocks of dimension $d_n$, and numbers $v_n,r_n>0$. Here $v_n$ will bound the distance of the limit operator from the $n$-th approximation, see~\eqref{eq:T}, and $r_n$ the sum of the errors in~\eqref{eq:split} from the $n$-th step on. The operators and
spaces of Sections~\ref{sec:models} and~\ref{sec:steps} for the passage from $E_n$ to $E_{n+1}$ carry the index $n$; in particular $E_{n+1}=E_n^{D_n}\oplus R_n$ with the normal operator $N_n$ on $R_n$, and $\mathcal W_n=\mathcal W(E_n)$. The constant $\kappa_n$ is the number $\kappa$ of Subsection~\ref{ss:models} for $E_n$, and
\begin{equation}\label{eq:beta}
\beta_n=2^{-n-2}\min_{0\le m\le n}\kappa_m^{-1},\qquad\varrho_n=\frac{\tau_{n+1}^2}{2\kappa_n}.
\end{equation}

\emph{Start.} $E_0$ is $\C^7$, with one block, $S_0$ is $\frac18$ times the forward shift, and $r_0=1$.

\emph{Choice of $v_n$.} When the $n$-th model is known (and, for $n\ge1$, the constant $C_n$ below), choose $v_n>0$ with
\begin{equation}\label{eq:vn}
\begin{gathered}
v_n\le\tau_n,\qquad v_n\le v_{n-1}/2\ \text{ and }\ C_nv_n\le\tau_n\quad(n\ge1),\\
v_n\,\max\bigl(\tau_n^{-1},\,\|(S_n-\zeta)^{-1}\|\bigr)\le\tfrac12\quad\text{for all }\zeta\in\C\text{ with }\dist(\zeta,\Sigma)\ge\tau_n .
\end{gathered}
\end{equation}
This is possible: since $S_n$ is nilpotent and $0\in\Sigma$, the norm $\|(S_n-\zeta)^{-1}\|$ is bounded on the set of these $\zeta$.

\emph{Step from $n$ to $n+1$.} Apply Proposition~\ref{prop:lift} to the $n$-th model with $\gamma=v_n/4$, $\delta=r_n/2$ and $\varepsilon=\tau_{n+1}$. This gives $D_n,W_n,\theta_n$ and a constant $C=:C_{n+1}$. Let $0<\mu_n<\min(\theta_n,v_n/4,1-\|W_n\|)$, and make the step of Section~\ref{sec:steps} that belongs to the residue of $n$ modulo $4$:
\begin{itemize}
\item the splitting step with $\mu=\mu_n$ and $\varrho=\varrho_n$ if $n\equiv0$;
\item the graph step with $\mu=\mu_n$, $\varrho=\varrho_n$ and $\beta=\beta_n$ if $n\equiv1$;
\item the test step if $n\equiv2$;
\item the normal step with $\mu=\mu_n$ and $\Xi=\Xi_n$ if $n\equiv3$; this is possible, since $\mu_n<\min(1-\|W_n\|,\frac14)$.
\end{itemize}
Put $N_n=0$ in the first three cases. If $n\equiv2$, let $\varpi_n$ be the number $\varpi$ of Lemma~\ref{lem:detect} for $\tau=\tau_n$, which is applicable since $\varrho_{n-1}\le\tau_n^2/2$, and put $r_{n+1}=\min(r_n/2,\varpi_n\tau_n/4)$. In all other cases let $r_{n+1}=r_n/2$. For $G\in\mathcal B(E_n)$ let
\[
\Gamma_n(G)=G^{\oplus D_n}\oplus0_{R_n},\qquad\tilde\Gamma_n(G)=G^{\oplus D_n}\oplus N_n .
\]
Then
\begin{equation}\label{eq:step}
\|S_{n+1}-\tilde\Gamma_n(S_n)\|\le\|S_{n+1}-W_n\oplus N_n\|+\|W_n-S_n^{\oplus D_n}\|\le v_n/2 ,
\end{equation}
and by~\eqref{eq:lift} for all $U,V\in\mathcal W_n$ there is $q\in z\C[z]$ with
\begin{equation}\label{eq:split}
\begin{gathered}
|q|_1\le C_{n+1},\qquad\sup_\Sigma|q|\le\tau_{n+1},\\
q(S_{n+1})\in\mathcal W_{n+1},\qquad\|q(S_{n+1})-\Delta_n(U,V)\|\le r_n/2\le r_n-r_{n+1}.
\end{gathered}
\end{equation}
The dimensions $d_n$ are strictly increasing.

\subsection{The limit}\label{ss:limit}
We regard $E_n$ as a subspace of $E_{n+1}$ by means of the isometry $\iota_n$, and let $\HH$ be the completion of $\bigcup_nE_n$, a separable infinite-dimensional Hilbert space. Let $P_n$ be the orthogonal projection of $\HH$ onto $E_n$. The maps $\Lambda_{n,\pm}:E_{n+1}\to E_n$ are the identity on $E_n$. For $x\in E_n$ we have $x=2^{-1/2}(x,0,\dots,0,x;0)$ in $E_{n+1}$.

Let $G\in\mathcal B(E_n)$. We have $\Gamma_n(G)\iota_n=\iota_nG=\tilde\Gamma_n(G)\iota_n$. Therefore the operators $\Gamma_{m-1}\cdots\Gamma_n(G)$ on $E_m$, $m\ge n$, define an operator $\hat G$ on $\HH$ with $\|\hat G\|=\|G\|$ and $\hat G|_{E_n}=G$. Likewise $\tilde\Gamma_{m-1}\cdots\tilde\Gamma_n(S_n)$, $m\ge n$, define an operator $\tilde S_n$ on $\HH$ with $\tilde S_n|_{E_n}=S_n$ and
$\|\tilde S_n\|\le1$, since $\|N_j\|\le1/8$. Because $\tilde\Gamma_j(G)-\tilde\Gamma_j(G')=\Gamma_j(G-G')$, \eqref{eq:step} gives $\|\tilde S_{n+1}-\tilde S_n\|\le v_n/2$. Since $v_{j+1}\le v_j/2$, the limit
\begin{equation}\label{eq:T}
T=\lim_n\tilde S_n\quad\text{exists in norm, and}\quad\|T-\tilde S_n\|\le v_n,\quad\|T\|\le1 .
\end{equation}

\begin{lemma}\label{lem:cert}
Let $n\ge1$, and let $q$ be a polynomial with $|q|_1\le C_n$ and $\sup_\Sigma|q|\le\tau_n$. Then $\|\widehat{q(S_n)}-q(T)\|\le2\tau_n$.
\end{lemma}

\begin{proof}
By~\eqref{eq:price}, \eqref{eq:T} and~\eqref{eq:vn}, $\|q(\tilde S_n)-q(T)\|\le C_nv_n\le\tau_n$. Let $Y_m$ be the restriction of $q(\tilde S_n)-\widehat{q(S_n)}$ to $E_m$, $m\ge n$. Then $Y_n=0$ and $Y_{m+1}=Y_m^{\oplus D_m}\oplus q(N_m)$, and $\|q(N_m)\|\le\sup_\Sigma|q|$, as $N_m$ is normal with $\sigma(N_m)\subseteq\Sigma$. So $\|Y_m\|\le\tau_n$ for all $m$.
\end{proof}

For $f\in L$ let $\Pi_f^{(n)}:E_{n+1}\to E_n$ be the operators in~\eqref{eq:retr}. We have $\|\Pi_f^{(n)}-\iota_n^*\|\le\beta_n$ in all cases. For $m>n$ the products $\Pi_f^{(n)}\Pi_f^{(n+1)}\cdots\Pi_f^{(m-1)}:E_m\to E_n$ are compatible, because $\Pi_f^{(m)}\iota_m=1$, and have norm at most $\prod_j(1+\beta_j)\le2$. They define operators $\Pi_{f,n}:\HH\to E_n$ with
\begin{equation}\label{eq:R}
\begin{gathered}
\|\Pi_{f,n}\|\le2,\qquad\Pi_{f,n}|_{E_n}=1,\qquad\Pi_{f,n}E_m[I_m(f)]\subseteq E_n[I_n(f)]\quad(m\ge n),\\
\|\Pi_{f,n}-P_n\|\le2\sum_{j\ge n}\beta_j\le2^{-n}\kappa_n^{-1}.
\end{gathered}
\end{equation}
For the last line of~\eqref{eq:R} note that $P_n|_{E_m}=\iota_n^*\cdots\iota_{m-1}^*$; so the products of the $\Pi_f^{(j)}$ and of the $\iota_j^*$, $n\le j<m$, differ by at most $\prod_{j\ge n}(1+\beta_j)-1\le2\sum_{j\ge n}\beta_j$; the last inequality holds because $\sum_j\beta_j\le\frac12$ and $e^t-1\le2t$ for $0\le t\le\frac12$.

\section{The subspaces}\label{sec:spaces}

For $f\in L$ let $\HH_f$ be the closure of $\bigcup_nE_n[I_n^{\le f}]$, see~\eqref{eq:Inf}. This union is increasing because $A_{i,n}\subseteq A_{i,n+1}$. For $x\in E_n[I_n^{\le f}]$ and $m\ge n$ we have $\tilde S_mx=S_mx\in E_m[I_m^{\le f}]$, so $\HH_f\in\Lat T$. Clearly $\HH_0=0$, $\HH_1=\HH$, and $\HH_e\subseteq\HH_f$ if $e\le f$. The sets $I_n^{\le f}$ and $I_n(f)$ are related to $\HH_f$ by
\[
E_n[I_n^{\le f}]\subseteq\HH_f\cap E_n\subseteq E_n[I_n(f)];
\]
the second inclusion follows from~\eqref{eq:R}, see Lemma~\ref{lem:member}. In this section we show that $f\mapsto\HH_f$ is an isomorphism of $L$ onto a complete sublattice of the lattice of closed subspaces of $\HH$. The main point is the following criterion. The splitting steps are used in its proof and in the proof of Proposition~\ref{prop:embed}(b).

\begin{lemma}\label{lem:member}
For $f\in L$ and $v\in\HH$ the following statements are equivalent.
\begin{enumerate}[label=(\roman*)]
\item $v\in\HH_f$.
\item $\Pi_{f,n}v\in E_n[I_n(f)]$ for all $n\ge0$.
\item There is a sequence $n_1<n_2<\cdots$ with $n_k\equiv0$ modulo $4$ and $\dist(v,E_{n_k+1}[I_{n_k+1}(f)])\to0$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $m\ge n$, then $\Pi_{f,n}$ maps $E_m[I_m^{\le f}]\subseteq E_m[I_m(f)]$ into $E_n[I_n(f)]$ by~\eqref{eq:R}. So (i) implies (ii). Since $\Pi_{f,n}v-v=(\Pi_{f,n}-P_n)v+(P_nv-v)\to0$, (ii) implies (iii).

Suppose that (iii) holds. We first show that
\begin{equation}\label{eq:half}
\dist(v,\HH_f)\le2^{-1/2}\|v\|.
\end{equation}
Let $n=n_k$, and let $z\in E_{n+1}[I_{n+1}(f)]$ with $\|v-z\|\le2\dist(v,E_{n+1}[I_{n+1}(f)])+\frac1k$. Put $u=P_nv$ and $\omega_k=\|z-u\|$. Then $\omega_k\le\|z-v\|+\|v-u\|\to0$ as $k\to\infty$. Let $z_0$ be the first component of $z\in E_n^{D_n}\oplus R_n$. Since $u=2^{-1/2}(u,0,\dots,0,u;0)$ in $E_{n+1}$, we have $\|z_0-2^{-1/2}u\|\le\omega_k$, and the vector $y=(z_0,0,\dots,0,z_0;0)$ satisfies
\[
\|y-v\|\le\|y-u\|+\|u-v\|\le\sqrt2\,\omega_k+\|u-v\|\longrightarrow0 .
\]
By~\eqref{eq:firstcomp} $z_0\in E_n[I_{n+1}(f)\cap I_n]$, and by~\eqref{eq:c3} $\varphi_n(i)\le f$ for all $i\in I_{n+1}(f)\cap I_n$. So $z_0$ is the sum of its components $z_0^{(i)}$ with $\varphi_n(i)\le f$, and for each of them $A_{\varphi_n(i),n+1}\subseteq\HH_f$. By~\eqref{eq:splitprop}
\[
\dist\bigl((0,\dots,0,z_0;0),\HH_f\bigr)\le\varrho_n\sum_i\|z_0^{(i)}\|\le\varrho_n\kappa_n\|z_0\| .
\]
Hence $\dist(y,\HH_f)\le(1+\varrho_n\kappa_n)\|z_0\|$. As $k\to\infty$, the right side tends to $2^{-1/2}\|v\|$, because $\varrho_n\kappa_n=\tau_{n+1}^2/2\to0$. This proves~\eqref{eq:half}.

Let $v'$ be the orthogonal projection of $v$ onto $\HH_f$. It satisfies (ii) and therefore $\dist(v',E_n[I_n(f)])\to0$ as $n\to\infty$. So $v-v'$ also satisfies (iii), and~\eqref{eq:half} for $v-v'$ gives $\|v-v'\|=\dist(v-v',\HH_f)\le2^{-1/2}\|v-v'\|$. Hence $v=v'\in\HH_f$.
\end{proof}

\begin{proposition}\label{prop:embed}
\begin{enumerate}[label=(\alph*)]
\item $\HH_e\subseteq\HH_f$ if and only if $e\le f$, for $e,f\in L$.
\item For every nonempty $M\subseteq L$ the space $\HH_{\sup M}$ is the closed span of the spaces $\HH_f$, $f\in M$, and $\HH_{\inf M}=\bigcap_{f\in M}\HH_f$.
\item If $e<f$, then $\dim(\HH_f\ominus\HH_e)=\infty$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) and (c). Let $i\in B\setminus\{0\}$, $e\in L$ and $i\not\le e$. By~\eqref{eq:c2} there is $m$ with $i\in I_m\setminus I_m(e)$, and then $i\notin I_n(e)$ for all $n\ge m$ by~\eqref{eq:c1}. If $x\in A_{i,n}\cap\HH_e$ and $n\ge m$, then $x=\Pi_{e,n}x\in E_n[I_n(e)]$ by Lemma~\ref{lem:member}, and so $x=0$. Hence $A_{i,n}\cap\HH_e=0$ for all $n\ge m$. If $f\in L$ and $i\le f$, then $A_{i,n}\subseteq\HH_f$, so $\HH_f\not\subseteq\HH_e$ and, if $e<f$, $\dim(\HH_f\ominus\HH_e)\ge d_n$ for all $n\ge m$. If $f\not\le e$, there is $i\in B\setminus\{0\}$ with $i\le f$ and $i\not\le e$, since $f$ is the supremum of elements of $B$. This proves (a) and (c).

(b), \emph{suprema.} We first show for $h\in L$ that $\HH_h$ is the closure $\mathcal K$ of the union of the spaces $\HH_j$ with $j\in B$, $j\ll h$. This union is a linear space, since the set of these $j$ is directed, and $\mathcal K\subseteq\HH_h$. Let $x\in E_m[I_m^{\le h}]$, and let $n\ge m$, $n\equiv0$ modulo $4$. Then $x\in E_n[I_n^{\le h}]$, and in $E_{n+1}$ we have $x=2^{-1/2}(x,0,\dots,0,x;0)$. If $i\in I_n^{\le h}$, then $\varphi_n(i)\ll i\le h$ and $A_{\varphi_n(i),n+1}\subseteq\HH_{\varphi_n(i)}\subseteq\mathcal K$. By~\eqref{eq:splitprop} the distance of $(0,\dots,0,x;0)$ from $\mathcal K$ is at most $\varrho_n\kappa_n\|x\|$. So $\dist(x,\mathcal K)\le2^{-1/2}(1+\varrho_n\kappa_n)\|x\|$ for all these $n$, and therefore $\dist(x,\mathcal K)\le2^{-1/2}\|x\|$. By continuity this holds for all $x\in\HH_h$. For $x\in\HH_h\ominus\mathcal K$ it gives $x=0$. So $\mathcal K=\HH_h$.

Now let $h=\sup M$ and let $\mathcal K'$ be the closed span of the spaces $\HH_f$, $f\in M$. Clearly $\mathcal K'\subseteq\HH_h$. Let $j\in B\setminus\{0\}$, $j\ll h$. Since $h$ is the supremum of the directed set of the suprema of finite nonempty subsets of $M$, \ref{w3} and~\ref{w4} of Section~\ref{sec:lattices} give $f_1,\dots,f_r\in M$ and $a_s\in B$, $a_s\ll f_s$, with $j\le a_1\vee\dots\vee a_r$. Let $J$ be the set of the $a_s$ that are not $0$; it is not empty, since $j\ne0$. Let $i\in B\setminus\{0\}$, $i\le j$, and $x\in A_{i,m}$. For all $n\ge m$ with $n\equiv1$ modulo $4$ and $J\subseteq I_n$ we have $x\in A_{i,n}\subseteq A_{i,n}^{D_n}$, and by~\eqref{eq:column} the distance of $x$ from $\sum_{a\in J}A_{a,n+1}\subseteq\mathcal K'$ is at most $\varrho_n\|x\|$. So $x\in\mathcal K'$. Hence $\HH_j\subseteq\mathcal K'$ for all $j\in B$ with $j\ll h$, and $\HH_h\subseteq\mathcal K'$ by the first part.

\emph{Infima.} Let $h=\inf M$. Clearly $\HH_h\subseteq\bigcap_{f\in M}\HH_f$. Let $v$ be an element of the intersection and $n\ge0$. If $i\in I_n\setminus I_n(h)$, then $\ell_n(i)\not\le h$, so there is $f\in M$ with $\ell_n(i)\not\le f$, that is, $i\notin I_n(f)$. By Lemma~\ref{lem:member} the vector $\Pi_{f,n}v\in E_n[I_n(f)]$ has $i$-th component $0$. So by~\eqref{eq:R} the $i$-th component of $P_nv$ has norm at most $\|p_i\|\,2^{-n}\kappa_n^{-1}\|v\|$, where $p_i$ is the projection $x\mapsto x^{(i)}$ of $E_n$. Summing over $i$ we obtain $\dist(P_nv,E_n[I_n(h)])\le2^{-n}\|v\|$. So $\dist(v,E_n[I_n(h)])\to0$, and $v\in\HH_h$ by Lemma~\ref{lem:member}.
\end{proof}

By Proposition~\ref{prop:embed}(b), for every $v\in\HH$ there is a least element $\hat v\in L$ with $v\in\HH_{\hat v}$, namely $\hat v=\inf\{f\in L:v\in\HH_f\}$. The next lemma says that an element $a$ way below $\hat v$ can be detected in $v$ at all late stages.

\begin{lemma}\label{lem:late}
Let $v\in\HH$ and $a\in L$, $a\ll\hat v$. There are $\eta>0$ and $n_0$ such that $\dist(v,E_n[I_n(f)])\ge\eta$ for all $n\ge n_0$ and all $f\in L$ with $a\not\ll f$.
\end{lemma}

\begin{proof}
Otherwise there are $n_1<n_2<\cdots$ and $f_k\in L$ with $a\not\ll f_k$ and $\dist(v,E_{n_k}[I_{n_k}(f_k)])\to0$. Passing to a subsequence we may assume that for every $m$ the subset $I_m(f_k)$ of the finite set $I_m$ is the same set $\mathcal I_m$ for all sufficiently large $k$. Let $g_k=\inf_{l\ge k}f_l$ and $f=\sup_kg_k$. If $i\in\mathcal I_m$, then $\ell_m(i)\le f_l$ for all large $l$, so $\ell_m(i)\le f$. Thus $\mathcal I_m\subseteq I_m(f)$.

Fix $m$. For large $k$ the operator $\Pi_{f_k,m}$ maps $E_{n_k}[I_{n_k}(f_k)]$ into $E_m[\mathcal I_m]$, has norm at most $2$ and satisfies $\|\Pi_{f_k,m}v-P_mv\|\le2^{-m}\|v\|$. So
\[
\dist(P_mv,E_m[I_m(f)])\le\dist(P_mv,E_m[\mathcal I_m])\le2^{-m}\|v\|+2\dist(v,E_{n_k}[I_{n_k}(f_k)]),
\]
and letting $k\to\infty$ we get $\dist(P_mv,E_m[I_m(f)])\le2^{-m}\|v\|$. This holds for all $m$. By Lemma~\ref{lem:member} $v\in\HH_f$, that is, $\hat v\le f$. Hence $a\ll f=\sup_kg_k$, and $a\ll g_k$ for some $k$ by~\ref{w3} of Section~\ref{sec:lattices}. Since $g_k\le f_k$, this gives $a\ll f_k$, a contradiction.
\end{proof}

\section{There are no other invariant subspaces}\label{sec:excl}

\begin{proposition}\label{prop:excl}
$\Lat T=\{\HH_f:f\in L\}$.
\end{proposition}

\begin{proof}
Let $\mathcal N\in\Lat T$ and $e=\sup\{f\in L:\HH_f\subseteq\mathcal N\}$. Then $\HH_e\subseteq\mathcal N$ by Proposition~\ref{prop:embed}(b). Suppose that there is $v\in\mathcal N$ with $v\notin\HH_e$. Then $\hat v\not\le e$. Since $\hat v$ is the supremum of the elements of $B$ way below $\hat v$, there is $a\in B$ with $a\ll\hat v$ and $a\not\le e$; in particular $a\ne0$. Then $\HH_a\not\subseteq\mathcal N$, since otherwise $a\le e$. The spaces $A_{a,m}$ increase with $m$, and the closure of their union is $\HH_a$: if $i\in B\setminus\{0\}$, $i\le a$, and $x\in A_{i,m}$, then~\eqref{eq:column} with $J=\{a\}$ shows for all large $n\equiv1$ modulo $4$ that the distance of $x$ from $A_{a,n+1}$ is at most $\varrho_n\|x\|$. So there are $m_0$, a unit vector $g\in A_{a,m_0}$ and $w\in\mathcal N^\perp$ with $\ip gw\ne0$.

Let $\eta$ and $n_0$ be as in Lemma~\ref{lem:late} for $v$ and $a$, and choose $h\in(0,1]$ with $4h\le\eta$ and $4h\le|\ip gw|$. For vectors $x,y$ let $\|(x,y)\|^2=\|x\|^2+\|y\|^2$. Choose $n\equiv2$ modulo $4$, $n>\max(n_0,m_0)$, so large that $\tau_n\le h$ and $\max(\|(v,w)\|^2,\|v\|+2h,\|w\|+2h)\le n+1=1/\tau_n$, and that there are $v^\circ,w^\circ\in E_n$ with $\|v^\circ-v\|,\|w^\circ-w\|<h/4$. Put $s=n+1$, $\varpi=\varpi_n$ and $K_0=\varpi/h^2$.

The following three steps are those in \cite[Section~9]{LG26} and in the proof of \cite[Proposition~4.8]{Tom26b}.

\emph{Step 1. For all $x,y\in E_s$ there is $U\in\mathcal W_s$ with}
\[
\varpi\le\operatorname{Re}\ip{Ux}y+K_0\,\|(x-v^\circ,y-w^\circ)\|^2.
\]
If $\|(x-v^\circ,y-w^\circ)\|\ge h$, take $U=0$. Otherwise $\|x\|,\|y\|\le1/\tau_n$. Let $z=\Lambda_{n,-}x$ and $z'=\Lambda_{n,+}y$. Since $\Lambda_{n,\pm}$ is the identity on $E_n$ and has norm at most $\sqrt2$, $\|z-v\|\le\sqrt2h+h/4<2h$ and $\|z'-w\|<2h$. If $f\in L$ and $a\not\ll f$, then $\dist(z,E_n[I_n(f)])\ge\eta-2h\ge2h\ge\tau_n$. Moreover $\|z'\|\le\|w\|+2h\le1/\tau_n$, $g\in A_{a,m_0}\subseteq A_{a,n-1}$ and $|\ip g{z'}|\ge4h-2h\ge\tau_n$. So $(z,z')\in\mathcal D_a(\tau_n)$, and Lemma~\ref{lem:detect} applies.

\emph{Step 2. For all $m\ge s$ and $x,y\in E_m$ there is $U\in\mathcal W_m$ with}
\begin{equation}\label{eq:prop}
\varpi\le\operatorname{Re}\ip{Ux}y+K_0\,\|(x-v^\circ,y-w^\circ)\|^2+(r_s-r_m)\,\|(x,y)\|^2,
\end{equation}
\emph{and for $m>s$ there is a polynomial $q$ with $\|\hat U-q(T)\|\le2\tau_m$.} For $m=s$ this is Step~1. Suppose it holds for $m$, and let $x,y\in E_{m+1}$. Apply it to $(\Lambda_{m,-}x,\Lambda_{m,-}y)$ and to $(\Lambda_{m,+}x,\Lambda_{m,+}y)$, and let $U_-,U_+\in\mathcal W_m$ be the operators obtained. Take the mean of the two inequalities. By~\eqref{eq:average} the first terms give
$\operatorname{Re}\ip{\Delta_m(U_-,U_+)x}y$. By~\eqref{eq:energy} the mean of $\|(\Lambda_{m,\pm}x,\Lambda_{m,\pm}y)\|^2$ is at most $\|(x,y)\|^2$, and since $\Lambda_{m,\pm}v^\circ=v^\circ$ and $\Lambda_{m,\pm}w^\circ=w^\circ$, the mean of $\|(\Lambda_{m,\pm}x-v^\circ,\Lambda_{m,\pm}y-w^\circ)\|^2$ is at most $\|(x-v^\circ,y-w^\circ)\|^2$. Let $U=q(S_{m+1})$ with $q$ from~\eqref{eq:split} for $U_-,U_+$. Replacing $\Delta_m(U_-,U_+)$ by $U$ changes the first term by at most $(r_m-r_{m+1})\|x\|\|y\|\le(r_m-r_{m+1})\|(x,y)\|^2$. This gives~\eqref{eq:prop} for $m+1$, and the last claim follows from Lemma~\ref{lem:cert}.

\emph{Step 3: conclusion.} Let $x_m,y_m\in E_m$ with $x_m\to v$, $y_m\to w$, and let $U_m\in\mathcal W_m$ and $q_m$ be as in Step~2 for $(x_m,y_m)$, $m>s$. Since $q_m(T)v\in\mathcal N$ and $w\in\mathcal N^\perp$, we have $\ip{q_m(T)v}w=0$. As $\|\hat U_m\|\le1$ and $\hat U_m|_{E_m}=U_m$,
\[
|\ip{U_mx_m}{y_m}|\le\|x_m-v\|\|y_m\|+\|v\|\|y_m-w\|+2\tau_m\|v\|\|w\|\longrightarrow0 .
\]
Passing to the limit in~\eqref{eq:prop} and using $r_m>0$ and $r_s\le\varpi\tau_n/4$ we get
\[
\varpi\le K_0\,\|(v-v^\circ,w-w^\circ)\|^2+r_s\,\|(v,w)\|^2\le\frac\varpi{h^2}\cdot\frac{2h^2}{16}+\frac{\varpi\tau_n}4\cdot\frac1{\tau_n}<\varpi ,
\]
a contradiction. So $\mathcal N=\HH_e$.
\end{proof}

By Propositions~\ref{prop:embed} and~\ref{prop:excl}, $f\mapsto\HH_f$ is an isomorphism of $L$ onto $\Lat T$, and $\dim(\HH_f\ominus\HH_e)=\infty$ whenever $e<f$.

\section{Spectrum and topology}\label{sec:rest}

\begin{proof}[End of the proof of Theorem~\ref{thmA}]
\emph{The spectrum.} This part follows \cite[Subsection~4.10]{Tom26b} and \cite{NK26}. Let $\lambda\in\Sigma$. For $n\equiv3$ modulo $4$ choose $\zeta_n\in \Xi_n$ with $|\zeta_n-\lambda|\le\tau_n$ and, by~\eqref{eq:mark}, a unit vector $g_n\in R_n\subseteq E_{n+1}$ with $N_ng_n=\zeta_ng_n$. Then $\tilde\Gamma_n(S_n)g_n=\zeta_ng_n$, and~\eqref{eq:step} gives $\|S_{n+1}g_n-\zeta_ng_n\|\le v_n/2$. Since $\tilde S_{n+1}g_n=S_{n+1}g_n$, we get from~\eqref{eq:T}
\[
\|(T-\lambda)g_n\|\le v_{n+1}+v_n/2+|\zeta_n-\lambda|\longrightarrow0 .
\]
So $T-\lambda$ is not bounded below, and $\lambda\in\sigma(T)$.

Conversely let $\zeta\notin\Sigma$ and choose $n$ with $\tau_n\le\dist(\zeta,\Sigma)$. For all $m\ge n$ the restriction of $\tilde S_n-\zeta$ to $E_m$ is, after a permutation of the summands, an orthogonal sum of copies of $S_n-\zeta$ and of the $N_j-\zeta$, $n\le j<m$. The norms of the inverses are bounded
by $\max(\tau_n^{-1},\|(S_n-\zeta)^{-1}\|)$. So $\tilde S_n-\zeta$ is invertible with this bound for its inverse, and by~\eqref{eq:vn} and~\eqref{eq:T} $T-\zeta$ is invertible. Hence $\sigma(T)=\Sigma$.

\emph{The topology.} For $f\in L$ let $P_{\HH_f}$ be the orthogonal projection onto $\HH_f$. The Lawson topology of $L$ is metrizable. So let $f_k\to f$ in this topology and $x\in\HH$. It suffices to show that every subsequence of $(P_{\HH_{f_k}}x)$ has a subsequence that converges in norm to $P_{\HH_f}x$. We may therefore pass to subsequences, and we assume that $y_k=P_{\HH_{f_k}}x$ converges weakly to some $y$ and that for every $m$ the set $I_m(f_k)$ is the same set $\mathcal I_m$ for all large $k$. By the definition of the Lawson topology:
\begin{itemize}
\item if $a\ll f$, then $a\ll f_k$ for all large $k$;
\item if $a\le f_k$ for infinitely many $k$, then $a\le f$.
\end{itemize}
By the second statement $\mathcal I_m\subseteq I_m(f)$. By Lemma~\ref{lem:member} and~\eqref{eq:R}, $\dist(P_my_k,E_m[\mathcal I_m])\le2^{-m}\|x\|$ for all large $k$. Since $P_my_k\to P_my$ in norm as $k\to\infty$, we get $\dist(P_my,E_m[I_m(f)])\le2^{-m}\|x\|$ for all $m$, and Lemma~\ref{lem:member} gives $y\in\HH_f$. By the first statement and Proposition~\ref{prop:embed}(b), applied to the set of all $a\ll f$, the union of the spaces $\HH_a$ with $a\ll f$ is dense in $\HH_f$, and each of these spaces is contained in $\HH_{f_k}$ for large $k$. So for every $z\in\HH_f$ there are $z_k\in\HH_{f_k}$ with $z_k\to z$, and $\ip{x-y}z=\lim_k\ip{x-y_k}{z_k}=0$. Hence $y=P_{\HH_f}x$. Finally $\|y_k\|^2=\ip x{y_k}\to\ip xy=\|y\|^2$, so $y_k\to y$ in norm.

Thus $f\mapsto P_{\HH_f}$ is a continuous injective map from the compact space $L$ into the set of projections with the strong operator topology, which is a Hausdorff space. So it is a homeomorphism onto its image. If $\alpha$ is an arbitrary isomorphism of $L$ onto $\Lat T$, then $\alpha$ is the composition of an automorphism of $L$, which is a homeomorphism because the Lawson topology is determined by the order, and of the map $f\mapsto\HH_f$. So $\alpha$ is a homeomorphism as well.
\end{proof}

The next proposition shows that the countable basis is necessary for the last statement of Theorem~\ref{thmA}, since the set of projections on $\ell^2$ with the strong operator topology is separable and metrizable.

\begin{proposition}\label{prop:converse}
Let $L$ be a continuous lattice whose Lawson topology has a countable base of open sets. Then $L$ has a countable basis. In particular, this is the case if some isomorphism of $L$ onto $\Lat T$, with $T$ an operator on $\ell^2$, is a homeomorphism from $L$ with the Lawson topology onto $\Lat T$ with the strong operator topology.
\end{proposition}

\begin{proof}
Let $\mathcal U$ be a countable base of the Lawson topology. We show that the elements $\inf U$, $\emptyset\ne U\in\mathcal U$, form a basis of $L$. Let $a\ll b$ in $L$. There is $a'\in L$ with $a\ll a'\ll b$, and there is $U\in\mathcal U$ with $b\in U\subseteq\{x\in L:a'\ll x\}$. Then $a\le a'\le\inf U$. Moreover $\inf U\ll b$. Indeed, let $D$ be directed with $b\le\sup D$. By~\ref{w5} and~\ref{w7} of Section~\ref{sec:lattices} the net $(b\wedge d)_{d\in D}$ converges to $b\wedge\sup D=b$. So there is $d\in D$ with $b\wedge d\in U$, and $\inf U\le d$. Thus for every $a\ll b$ there is $U\in\mathcal U$ with $a\le\inf U\ll b$. It follows that the set of the elements $\inf U$ way below $b$ has the supremum $b$, and that it is directed: if $\inf U_1\ll b$ and $\inf U_2\ll b$, take $a=\inf U_1\vee\inf U_2$.
\end{proof}

\section{Completely distributive lattices and chains}\label{sec:cd}

A complete lattice $L$ is \emph{completely distributive} if $\inf_{s}\sup F_s=\sup_{\varphi}\inf_s\varphi(s)$ for every family $(F_s)_{s\in S}$ of nonempty subsets of $L$, where $\varphi$ runs through all maps with $\varphi(s)\in F_s$ for all $s$. For $a\in L$ let $a_-=\sup\{c\in L:a\not\le c\}$. Then
\begin{equation}\label{eq:minus}
a\not\le c\ \Rightarrow\ c\le a_-,\qquad\text{equivalently}\qquad c\not\le a_-\ \Rightarrow\ a\le c\qquad(a,c\in L).
\end{equation}
The following fact is due to Raney \cite{Ran52}; compare \cite{Lon75}.

\begin{lemma}\label{lem:raney}
Let $L$ be completely distributive and $b\in L$. Then $b=\sup\{a\in L:b\not\le a_-\}$. If $b\not\le a_-$, then $a\ll b$. In particular, $L$ is continuous.
\end{lemma}

\begin{proof}
For $b=0$ both sides of the equation are $0$. Let $b\ne0$, and let $S$ be the set of all $F\subseteq L$ with $\sup F\ge b$; all these sets are nonempty, and $\{b\}\in S$. By complete distributivity, applied to the family $(F)_{F\in S}$, $b$ is the supremum of the elements $a=\inf_{F\in S}\varphi(F)$, where $\varphi(F)\in F$ for all $F\in S$. For such an element $a$ the set $F_0=\{c:a\not\le c\}$ does not belong to $S$, since $a\le\varphi(F)\in F$ for all $F\in S$. So $b\not\le\sup F_0=a_-$. Conversely, if $b\not\le a_-$, then $a\le b$ by~\eqref{eq:minus}. This proves the first statement. Let $b\not\le a_-$ and let $D$ be directed with $b\le\sup D$. Then $\sup D\not\le a_-$, so there is $d\in D$ with $d\not\le a_-$, and $a\le d$ by~\eqref{eq:minus}. So $a\ll b$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thmB}]
(i) implies (ii), and (iii) implies (i) by Theorem~\ref{thmA} and Lemma~\ref{lem:raney}. Let (ii) hold, and let $Y$ be the closed unit ball of the dual space of $X$ with the weak* topology. Since $X$ is separable, $Y$ is compact and metrizable, and $X\times Y$ is a separable metrizable space. So its subspace
\[
\mathcal Q=\{(u,w)\in X\times Y:\text{there is }a\in L\text{ with }u\in X_a\text{ and }w|_{X_{a_-}}=0\}
\]
is separable. (The set $\mathcal Q$ is natural in this context: if $(u,w)\in\mathcal Q$, then by~\eqref{eq:minus} the rank-one operator $x\mapsto w(x)u$ leaves every $X_b$ invariant; compare \cite{Lon75}. For lattices of down-sets a similar argument is in \cite{LG26b}.) Let $\{(u_k,w_k):k\ge1\}$ be a countable dense subset of $\mathcal Q$, and let $a_k\in L$ with $u_k\in X_{a_k}$ and $w_k=0$ on $X_{(a_k)_-}$. We show that
\begin{equation}\label{eq:countsup}
b=\sup\{a_k:k\ge1,\ b\not\le(a_k)_-\}\qquad(b\in L).
\end{equation}
Let $c$ be the right side. Then $c\le b$ by Lemma~\ref{lem:raney}. Suppose that $b\not\le c$. By Lemma~\ref{lem:raney} there is $a\in L$ with $b\not\le a_-$ and $a\not\le c$. So $X_a\not\subseteq X_c$ and $X_b\not\subseteq X_{a_-}$, and there are $u\in X_a\setminus X_c$ and, by the Hahn--Banach theorem, $w\in Y$ that vanishes on $X_{a_-}$ but not on $X_b$. Then $(u,w)\in\mathcal Q$. The set of all $(u',w')\in X\times Y$ such that $u'\notin X_c$ and $w'$ does not vanish on $X_b$ is open. So it contains some $(u_k,w_k)$. Since $w_k=0$ on $X_{(a_k)_-}$, we have $X_b\not\subseteq X_{(a_k)_-}$, that is, $b\not\le(a_k)_-$. Hence $a_k\le c$ and $u_k\in X_{a_k}\subseteq X_c$, a contradiction. This proves~\eqref{eq:countsup}.

Let $B$ be the countable set that consists of $0$ and of the suprema of finitely many of the $a_k$. For $b\in L$ the set $\{a\in B:a\ll b\}$ contains $0$ and is closed under finite suprema, so it is directed. By Lemma~\ref{lem:raney} it contains all $a_k$ with $b\not\le(a_k)_-$, so by~\eqref{eq:countsup} its supremum is $b$. Thus $B$ is a countable basis.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{corC}]
We first show that every complete chain $L$ is completely distributive. Let $(F_s)$ be a family of nonempty subsets of $L$, $m=\inf_s\sup F_s$ and $c=\sup_\varphi\inf_s\varphi(s)$, where $\varphi$ runs through the maps with $\varphi(s)\in F_s$ for all $s$. Clearly $c\le m$. Suppose that $c<m$. If there is $c'$ with $c<c'<m$, then every $F_s$ contains an element larger than $c'$, and the choice of such elements gives $c\ge c'$. If there is no such $c'$, then every $F_s$ contains an element that is at least $m$, since otherwise $\sup F_s\le c$, and we get $c\ge m$. Both are impossible.

Let $C\subset\R$ be compact with at least two elements. Suprema and infima in $\R$ of nonempty subsets of $C$ belong to $C$, so $C$ is a complete chain. The map $t\mapsto L^2((-\infty,t])\subseteq L^2(\R)$ is an order embedding. So Theorem~\ref{thmB} shows that $C$ is isomorphic to $\Lat T$ for an operator $T$ on $\ell^2$. The converse is well known, see \cite{Dav88}; here is a short proof. Let $\Lat T$ be totally ordered, let $\{x_k:k\ge1\}$ be dense in the unit ball of $\ell^2$, and for $N\in\Lat T$ let $g(N)=\sum_k2^{-k}\|P_Nx_k\|^2$, where $P_N$ is the orthogonal projection onto $N$. If $N\subsetneq N'$, then $g(N)<g(N')$. Every sequence in $\Lat T$ has a monotone subsequence, this subsequence converges in the strong operator topology to its supremum or infimum, which belongs to $\Lat T$, and the values of $g$ converge as well. So the image of $g$ is compact, and $g$ is an isomorphism of $\Lat T$ onto a compact subset of $\R$ with at least two elements.
\end{proof}

\section{Examples}\label{sec:ex}

\begin{proof}[Proof of Corollary~\ref{corD}]
(a) Let $L$ be the set of closed two-sided ideals of $A$, ordered by inclusion. It is a complete lattice; the supremum of a directed set $D\subseteq L$ is the closure of $\bigcup D$. For a self-adjoint $x\in A$ and $\varepsilon>0$ let $(x-\varepsilon)_+$ be defined by the functional calculus, and for $y\in A$ let $I(y)$ be the closed two-sided ideal generated by $y$. If $K\in L$, $x\ge0$ and the image of $x$ in $A/K$ has norm at most $\varepsilon$, then $(x-\varepsilon)_+\in K$, since its image in $A/K$ is $0$.

Let $K\in L$, $x\in K$, $x\ge0$ and $\varepsilon>0$. Then $I((x-\varepsilon)_+)\ll K$. Indeed, let $D$ be directed and $K\subseteq\sup D$. There are $J\in D$ and $y\in J$ with $\|x-y\|<\varepsilon$. So the image of $x$ in $A/J$ has norm less than $\varepsilon$, and $(x-\varepsilon)_+\in J$.

Let $\{x_k:k\ge1\}$ be dense in the set of positive elements of $A$, and let $B$ consist of $0$ and of the suprema of finitely many of the ideals $I((x_k-\frac1m)_+)$, $k,m\ge1$. Let $K\in L$. The set $\{J\in B:J\ll K\}$ contains $0$ and is closed under finite suprema, so it is directed. Let $x\in K$, $x\ge0$, $m\ge1$, and choose $k$ with $\|x-x_k\|\le\frac1{2m}$. The image of $x_k$ in $A/K$ has norm at most $\frac1{2m}$, so $x'=(x_k-\frac1{2m})_+\in K$ and $J=I((x_k-\frac1m)_+)=I((x'-\frac1{2m})_+)\ll K$. Moreover $(x_k-\frac1m)_+\in J$ and $\|x-(x_k-\frac1m)_+\|\le\frac3{2m}$. Since $m$ is arbitrary, $x$ belongs to the supremum of $\{J\in B:J\ll K\}$. As $K$ is spanned by its positive elements, this supremum is $K$. So $L$ is continuous, $B$ is a countable basis, and $L$ has at least two elements. The claim follows from Theorem~\ref{thmA}.

(b) The $C^*$-algebra $C_0(S)$ is separable, and $U\mapsto C_0(U)$ is an isomorphism of the lattice of open subsets of $S$ onto the lattice of its closed ideals. So (a) gives $T$ and an isomorphism $U\mapsto\HH_U$ of the lattice of open subsets onto $\Lat T$. Then $F\mapsto(\HH_{S\setminus F})^\perp$ is an isomorphism of the lattice of closed subsets of $S$ onto $\Lat T^*$.
\end{proof}

By the duality theorem of Hofmann and Lawson the distributive continuous lattices are, up to isomorphism, the lattices of open subsets of locally compact sober spaces \cite[Chapter~V]{GHKLMS}. For the lattice in Corollary~\ref{corD}(a) this space is the primitive ideal space of $A$.

\begin{remark}\label{rem:cube}
Let $X$ be a compact metric space and $L$ the lattice of its open subsets. For $U,V\in L$ and $F=X\setminus V$ we have $U\ll V$ if and only if $F\cap\overline U=\emptyset$, and $U\not\subseteq V$ if and only if $F\cap U\ne\emptyset$. For an open set $O$ the set of all closed $F\subseteq O$ is the union of the sets $\{F:F\cap\overline U=\emptyset\}$ over all open $U\supseteq X\setminus O$. Hence $V\mapsto X\setminus V$ is a homeomorphism from $L$ with the Lawson topology onto the set of closed subsets of $X$ with the Vietoris topology, which on nonempty closed sets is the topology of the Hausdorff metric. By a theorem of Schori and West \cite{SW75} the space of nonempty closed subsets of $[0,1]$ is homeomorphic to the Hilbert cube. For $X=[0,1]$ Theorem~\ref{thmA} therefore gives an operator $T$ on $\ell^2$ such that the set of its closed invariant subspaces different from $\ell^2$, with the strong operator topology, is homeomorphic to the Hilbert cube. For $T^*$ the same holds for the set of nonzero closed invariant subspaces.
\end{remark}

\subsection*{Inverse limits of finite lattices}
Let $L_0\leftarrow L_1\leftarrow\cdots$ be a sequence of finite lattices with at least two elements and of surjective order-preserving maps that preserve $0$ and $1$. The inverse limit $X$ carries the order and the topology induced by the product of the discrete spaces $L_n$. It is a compact totally disconnected space with a closed order, and it is a complete lattice \cite[Lemma~2.2]{YR26}. By \cite[Theorem~4]{YR26} there is a quasinilpotent operator $T$ on $\ell^2$ with infinite-dimensional gaps such that $\Lat T$, with the strong operator topology, is order isomorphic and homeomorphic to $X$.

Every algebraic lattice $L$ with at least two elements and countably many compact elements is isomorphic to such a limit. To see this, let $F_0\subseteq F_1\subseteq\cdots$ be finite sets of compact elements with $0\in F_n$ and $|F_n|\ge2$ that are closed under $\vee$ and whose union contains all compact elements. Then each $F_n$ is a lattice, and $x\mapsto\max\{k\in F_n:k\le x\}$ defines compatible maps $L\to F_n$ and $F_{n+1}\to F_n$, which are surjective, order-preserving and preserve $0$ and $1$. Elements of $L$ with the same images in all $F_n$ are equal. If $(k_n)$ is a compatible sequence in $\prod_nF_n$, then it is increasing; let $x=\sup_nk_n$. A compact $k\in F_n$ with $k\le x$ satisfies $k\le k_m$ for some $m\ge n$ and hence $k\le k_n$. So $x$ is mapped to $(k_n)$. The inverse map $(k_n)\mapsto\sup_nk_n$ preserves the order. Hence $L$ is isomorphic to the limit. For a compact element $k$ the set $\{x\in L:k\le x\}$ is open and closed in the Lawson topology, so the maps $L\to F_n$ are continuous, and the isomorphism is a homeomorphism.

\begin{proposition}\label{prop:YR}
Let $L$ be a continuous lattice with a countable basis that is not algebraic. Then $L$ is not isomorphic, as an ordered set, to an inverse limit $X$ as above.
\end{proposition}

\begin{proof}
\emph{Step 1.} By~\ref{w5}--\ref{w7} of Section~\ref{sec:lattices}, $L$ with the Lawson topology is a compact topological semilattice with respect to $\wedge$, its order is closed, and monotone nets converge to their suprema and infima. We show that $L$ is not totally disconnected. Otherwise let $a\ll b$ in $L$, let $V$ be an open and closed set with $b\in V\subseteq\{x:a\ll x\}$, and let $c$ be a minimal element of the compact set $\{x\in V:x\le b\}$. Since $c$ is the limit of the directed set of the elements $x\ll c$, one of these elements belongs to $V$, and it equals $c$ by minimality. So $c$ is compact and $a\le c\le b$. Hence every $b\in L$ is the supremum of the compact elements $c\le b$, and $L$ is algebraic, a contradiction.

\emph{Step 2.} We show that there is $C\subseteq L$ with $C\cong[0,1]$ that contains the suprema and infima in $L$ of its nonempty subsets. By Step~1 there are a connected set $K\subseteq L$ and $p,q\in K$ with $p\not\le q$. Then $p\wedge K$ is connected and contains $p$ and $p\wedge q\ne p$. The closed subsemilattice generated by $p\wedge K$ is connected and has greatest element $p$. By Koch's arc theorem \cite{Koc59}, see also \cite[Section~VI-5]{GHKLMS}, it contains a compact connected chain $C$ with more than one element. Since $L$ is metrizable, $C\cong[0,1]$. Monotone nets in $L$ converge to their suprema and infima, so $C$ has the required property.

\emph{Step 3.} Suppose that there is an isomorphism of $L$ onto $X$, and let $C'$ be the image of $C$. Let $x$ belong to the closure of $C'$ in $X$. Since the order of $X$ is closed, $x$ is comparable with all elements of $C'$ and $\min C'\le x\le\max C'$. If $x\notin C'$, then $\sup\{c\in C':c\le x\}$ and $\inf\{c\in C':c\ge x\}$ are two different elements of $C'$ with no element of $C'$ between them, which is impossible since $C'\cong[0,1]$. So $C'$ is compact. A compact topology on $C'$ with a closed order is the order topology. So $C'$ is connected, but $X$ is totally disconnected.
\end{proof}

\section{Lattices of closed subspaces}\label{sec:nec}

In this section we ask which complete lattices are isomorphic to complete lattices of closed subspaces of Banach spaces. The construction of the operator $T$ enters only through Theorem~\ref{thmA}.

Let $L$ be a complete lattice and $X$ a Banach space. A \emph{representation} of $L$ on $X$ is an isomorphism $b\mapsto X_b$ of $L$ onto a complete lattice of closed subspaces of $X$. So $X_b\subseteq X_c$ if and only if $b\le c$, and for every nonempty $M\subseteq L$ the intersection of the spaces $X_b$, $b\in M$, is $X_{\inf M}$, and their closed span is $X_{\sup M}$. We do not require that $X_0=0$ or $X_1=X$, or that the spaces $X_b$ are the invariant subspaces of an operator. If $D\subseteq L$ is directed, then the union of the spaces $X_d$, $d\in D$, is a linear space, and hence $X_{\sup D}$ is its closure. If $X$ is reflexive and $b\mapsto X_b$ is a representation of $L$ on $X$, then the annihilators $X_b^\perp\subseteq X^*$ form a representation of the dual lattice of $L$ on $X^*$: the annihilator of a closed span is the intersection of the annihilators, and the annihilator of an intersection is the weak*-closed span of the annihilators, which is their closed span because $X$ is reflexive.

We write $\N=\{1,2,\dots\}$.

\subsection{Proof of Theorem~\ref{thmE}}

\begin{lemma}\label{lem:weakdist}
Let $L$ be a meet-continuous lattice with a representation $b\mapsto X_b$ on a Banach space $X$, and for every $n\in\N$ let $(a_{n,k})_{k\in\N}$ be an increasing sequence in $L$. Then
\[
\inf_n\sup_ka_{n,k}=\sup_f\inf_na_{n,f(n)},
\]
where $f$ runs through all maps $f:\N\to\N$.
\end{lemma}

\begin{proof}
Let $b$ be the left side and $c$ the right side. Clearly $c\le b$. Let $x\in X_b$ and $\varepsilon>0$. Put $c_0=b$ and $x_0=x$. We choose successively numbers $f(1),f(2),\dots$ and vectors $x_n\in X_{c_n}$, where $c_n=b\wedge a_{1,f(1)}\wedge\dots\wedge a_{n,f(n)}$. Suppose that $x_{n-1}\in X_{c_{n-1}}$ has been chosen. Since $L$ is meet-continuous and $c_{n-1}\le b\le\sup_ka_{n,k}$, the elements $c_{n-1}\wedge a_{n,k}$, $k=1,2,\dots$, increase to $c_{n-1}$. So the union of the spaces $X_{c_{n-1}\wedge a_{n,k}}$ is dense in $X_{c_{n-1}}$, and there are $f(n)$ and $x_n\in X_{c_n}$ with $\|x_n-x_{n-1}\|<2^{-n}\varepsilon$.

The sequence $(x_n)$ converges to some $y$ with $\|y-x\|\le\varepsilon$. For $m\ge n$ we have $x_m\in X_{c_m}\subseteq X_{c_n}$. So $y\in X_{c_n}$ for all $n$, and hence $y\in X_e$ with $e=\inf_nc_n\le\inf_na_{n,f(n)}\le c$. Thus $\dist(x,X_c)\le\varepsilon$ for every $\varepsilon>0$, and $x\in X_c$. Hence $X_b\subseteq X_c$ and $b\le c$.
\end{proof}

A complete lattice is continuous if and only if the corresponding equation holds for arbitrary families of directed sets in place of sequences of increasing sequences \cite[Section~I-2]{GHKLMS}. In the proof of Theorem~\ref{thmE} we show that for a meet-continuous lattice with a countable join-dense subset the equation in the lemma is sufficient for continuity.

\begin{lemma}\label{lem:base}
A continuous lattice has a countable basis if and only if it has a countable join-dense subset.
\end{lemma}

\begin{proof}
A basis is join-dense. Conversely, let $U$ be a countable join-dense subset of the continuous lattice $L$, and let $B$ be the countable set of the suprema of the finite subsets of $U$. For $b\in L$ the set $\{w\in B:w\ll b\}$ contains $0=\sup\emptyset$ and is closed under finite suprema, so it is directed. Let $a\ll b$, and choose $a'$ with $a\ll a'\ll b$. Since $a'$ is the supremum of the directed set of the suprema of the finite sets of elements of $U$ below $a'$, there is $w\in B$ with $a\le w\le a'$, and $w\ll b$. So the supremum of $\{w\in B:w\ll b\}$ is $b$, and $B$ is a basis.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thmE}]
Clearly (i) implies (ii), and (iii) implies (i) by Lemma~\ref{lem:base} and Theorem~\ref{thmA}. Let (ii) hold, let $b\mapsto X_b$ be a representation of $L$ on a Banach space, and let $U$ be a countable join-dense subset of $L$. Let $b\in L$ and $b_0=\sup\{a\in L:a\ll b\}$. We have to show that $b\le b_0$. Let $U_0$ be the set of all $u\in U$ with $u\le b$ for which $u\ll b$ does not hold. If $U_0=\emptyset$, then $b$ is a supremum of elements way below $b$, and $b\le b_0$. Let $U_0\ne\emptyset$.

Let $u\in U_0$. We claim that there is an increasing sequence in $L$ with supremum $b$ none of whose terms is above $u$. There is a directed set $D\subseteq L$ with $b\le\sup D$ and $u\not\le d$ for all $d\in D$. The set $U_D$ of all $v\in U$ that lie below some element of $D$ is countable, and $\sup U_D=\sup D$, since every element of $D$ is the supremum of a subset of $U$. If $U_D$ were empty, then $\sup D=0$, so $b=0$ and $u=0\le d$ for $d\in D$, which is impossible. Let $v_1,v_2,\dots$ be an enumeration of $U_D$, with repetitions if $U_D$ is finite. Since $D$ is directed, there are $d_1\le d_2\le\cdots$ in $D$ with $v_k\le d_k$. Then $\sup_kd_k\ge\sup D\ge b$, and by meet-continuity the elements $b\wedge d_k$ increase to $b$. Since $u\not\le b\wedge d_k$, this proves the claim.

Let $u_1,u_2,\dots$ be an enumeration of $U_0$, with repetitions if $U_0$ is finite, and let $(a_{n,k})_k$ be a sequence as in the claim for $u=u_n$. For $f:\N\to\N$ let $e_f=\inf_na_{n,f(n)}$. If $u\in U$ and $u\le e_f$, then $u\le b$, and $u\notin U_0$, because $u_n\not\le a_{n,f(n)}$ for all $n$. So $u\ll b$ and $u\le b_0$. As $e_f$ is the supremum of a subset of $U$, we get $e_f\le b_0$. Since $\sup_ka_{n,k}=b$ for all $n$, Lemma~\ref{lem:weakdist} gives $b=\sup_fe_f\le b_0$. So $L$ is continuous.
\end{proof}

\begin{remark}\label{rem:embed}
In Theorem~\ref{thmE}(ii) it is not enough that $L$ is isomorphic, as an ordered set, to a set of closed subspaces; in Theorem~\ref{thmB}(ii) this is enough. Let $\{u_1,u_2,\dots\}$ be a join-dense subset of a complete lattice $L$, let $(e_n)$ be an orthonormal basis of $\ell^2$, and for $a\in L$ let $X_a$ be the closed span of all $e_n$ with $u_n\le a$. Then $X_a\subseteq X_b$ if and only if $a\le b$, and $X_{\inf M}=\bigcap_{a\in M}X_a$ for every nonempty $M\subseteq L$. This holds whether $L$ is continuous or not.
\end{remark}

\begin{remark}\label{rem:complete}
The proofs of Lemma~\ref{lem:weakdist} and of the implication from (ii) to (iii) use only that $X$ is complete, that $X_b\subseteq X_c$ if and only if $b\le c$, that the infima of decreasing sequences in $L$ correspond to intersections and that the suprema of increasing sequences correspond to closures of unions. So Theorem~\ref{thmE} remains true if real Banach spaces are allowed in (ii), and also if in (ii) the space is replaced by a completely metrizable topological group, closed subspaces by closed subgroups, and closed spans by the closed subgroups generated.
\end{remark}

\subsection{The hypotheses of Theorem~\ref{thmE}}

Neither the meet-continuity nor the countable join-dense subset can be omitted in Theorem~\ref{thmE}.

We begin with the meet-continuity. Let $G$ be the lattice of subgroups of $\mathbb Z$ and let $L$ be its dual. Since $G$ is algebraic and countable, $L$ is isomorphic to $\Lat T^*$ for an operator $T$ as in Theorem~\ref{thmA}. So $L$ is a countable distributive lattice that satisfies (i). It is not meet-continuous and hence not continuous: in $G$ the intersection of the groups $2^k\mathbb Z$, $k\in\N$, is $\{0\}$, and $3\mathbb Z+\{0\}=3\mathbb Z$, while $3\mathbb Z+2^k\mathbb Z=\mathbb Z$ for all $k$.

Now we turn to the countable join-dense subset. Let $T$ be the multiplication by the independent variable on $L^2(0,1)$. Then $\Lat T$ is isomorphic to the lattice of Lebesgue measurable subsets of $(0,1)$ modulo null sets, since every invariant subspace of the self-adjoint operator $T$ reduces $T$ and the commutant of $T$ is $L^\infty(0,1)$. This lattice is a complete Boolean algebra and hence meet-continuous. If $0\ne a\le b$ in this lattice, then $b$ is the supremum of an increasing sequence of elements $c_k$ with $a\not\le c_k$. So $a\ll b$ holds only for $a=0$, and the lattice is not continuous. Hence (i) does not imply (iii) without the countable join-dense subset; see also Proposition~\ref{prop:fan}(a). Nor does (iii) imply (i), even together with (ii): the lattice of all subsets of an uncountable set $J$ is continuous and isomorphic to the lattice of the subspaces $\ell^2(E)$, $E\subseteq J$, of $\ell^2(J)$, but by Theorem~\ref{thmB} it is not isomorphic to $\Lat T$ for an operator $T$ on $\ell^2$. The following remark shows that this also happens if the space in (ii) has dimension three.

\begin{remark}\label{rem:card}
There are complete lattices of subspaces of $\C^3$ that are not isomorphic to $\Lat T$ for any operator $T$ on $\ell^2$. Let $F$ be a subfield of $\C$. The subspaces of $\C^3$ that are spanned by vectors in $F^3$ form a complete sublattice of the lattice of all subspaces of $\C^3$. It is continuous, since all its chains are finite. It is isomorphic to the lattice of subspaces of $F^3$, which determines $F$ up to isomorphism by the fundamental theorem of projective geometry. There are only $2^{\aleph_0}$ operators on $\ell^2$, but there are $2^{2^{\aleph_0}}$ pairwise non-isomorphic subfields of $\C$. So there are fields $F$ for which this lattice is not isomorphic to $\Lat T$ for an operator $T$ on $\ell^2$.

To see that there are so many subfields, let $I$ be a totally ordered set with $2^{\aleph_0}$ elements, and let $F_I$ be the real closure of the ordered field $\mathbb Q(t_i:i\in I)$ in which the $t_i$ are larger than all rational numbers and $t_i^n<t_j$ for all $n\ge1$ and $i<j$. Then $F_I$ is isomorphic to a subfield of $\C$. It determines $I$ up to isomorphism, because the order of a real closed field is determined by the field, and the value group of the natural valuation of $F_I$ is the direct sum of copies of $\mathbb Q$ over $I$ with the lexicographic order, so that $I$ is isomorphic to the ordered set of the archimedean classes of its nonzero elements. There are $2^{2^{\aleph_0}}$ pairwise non-isomorphic sets $I$: let $\Omega$ be the least ordinal of cardinality $2^{\aleph_0}$, and for $M\subseteq\Omega$ take the ordered sum over $\alpha<\Omega$ of a chain with two elements if $\alpha\in M$ and three elements if $\alpha\notin M$, followed in each case by a copy of $\mathbb Q$.
\end{remark}

\subsection{Countable lattices}

\begin{proof}[Proof of Corollary~\ref{corF}(b) and (c)]
(b) By Theorem~\ref{thmE}, with the join-dense subset $L$, it suffices to show that a countable continuous lattice $L$ is algebraic. Let $a\ll b$ in $L$. By the interpolation property there are elements $c_r$, for the dyadic rational numbers $r\in(0,1)$, with $a\ll c_r\ll b$ and with $c_r\ll c_s$ for $r<s$. For $t\in(0,1)$ let $e_t=\sup\{c_r:r<t\}$. Since $L$ is countable, there are $t<t'$ with $e_t=e_{t'}$. Choose dyadic numbers $r<s$ in $(t,t')$. Then $e_t\le c_r\ll c_s\le e_{t'}=e_t$. So $e_t$ is compact, and $a\le e_t\le b$. Hence every $b\in L$ is the supremum of the compact elements below $b$.

(c) Let $P$ be the set of all maps $h:\N\to\N\cup\{\infty\}$ with $h(n)=\infty$ for all but finitely many $n$, with the pointwise order, and let $L_0=P\cup\{0\}$ with a new least element $0$. Then $L_0$ is countable. A nonempty subset of $P$ has its pointwise supremum in $P$. Let $g$ be the pointwise infimum of a nonempty set $M\subseteq P$. If $g\in P$, then $g$ is the infimum of $M$. If $g\notin P$, then no element of $P$ lies below $g$, and the infimum of $M$ is $0$. So $L_0$ is a complete lattice. The infima of two elements of $P$ and the suprema of nonempty subsets of $P$ are pointwise. So $L_0$ is distributive and meet-continuous.

Let $a\in P$, and choose $n$ with $a(n)=\infty$. For $k\in\N$ let $a_k\in P$ be the map with the value $k$ at $n$ and the value $\infty$ elsewhere. The elements $a_k$ increase to the greatest element $1$ of $L_0$, and $a\not\le a_k$ for all $k$. So $a\ll1$ does not hold. Thus $0$ is the only element way below $1$, and $L_0$ is not continuous. By Theorem~\ref{thmE}, $L_0$ is not isomorphic to $\Lat T$ for any bounded operator $T$ on any Banach space.
\end{proof}

By Theorem~\ref{thmE}, a countable meet-continuous lattice that is not algebraic has no representation on any Banach space.

\subsection{Open subsets and closed subsets}

For a topological space $S$ let $\cO(S)$ be the lattice of its open subsets. It is meet-continuous, because $V\cap\bigcup_iV_i=\bigcup_i(V\cap V_i)$.

A family $\mathcal A$ of subsets of a topological space $S$ is called a \emph{network} if every open subset of $S$ is a union of sets in $\mathcal A$.

\begin{lemma}\label{lem:network}
Let $S$ be a topological space whose points are closed. If $\cO(S)$ has a representation on a separable Banach space, then $S$ has a countable network.
\end{lemma}

\begin{proof}
Let $V\mapsto X_V$ be a representation of $\cO(S)$ on a separable space $X$, and let $Y$ be the closed unit ball of $X^*$ with the weak* topology, which is compact and metrizable. For every $p\in S$ there is $w_p\in Y$ that vanishes on $X_{S\setminus\{p\}}$ but not on $X_S$. Let $V\in\cO(S)$. If $p\notin V$, then $X_V\subseteq X_{S\setminus\{p\}}$, so $w_p$ vanishes on $X_V$. If $p\in V$, then $X_S$ is the closed span of $X_V$ and $X_{S\setminus\{p\}}$, so $w_p$ does not vanish on $X_V$. Hence $V$ is the set of all $p$ with $w_p\in Y_V$, where $Y_V$ is the open set of all $w\in Y$ that do not vanish on $X_V$. Let $G_1,G_2,\dots$ be a base of the topology of $Y$. The sets $\{p\in S:w_p\in G_n\}$, $n\in\N$, form a network.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{corF}(a)]
\emph{Step 1. If $S$ is a Hausdorff space, then $\cO(S)$ is continuous if and only if $S$ is locally compact.} This is well known \cite[Chapter~V]{GHKLMS}, and for Hausdorff spaces it is easy. If $S$ is locally compact and $p\in V\in\cO(S)$, there is an open set $W$ with $p\in W$ whose closure is compact and contained in $V$, and then $W\ll V$. So $V$ is the union of the open sets way below $V$.

Conversely, let $\cO(S)$ be continuous. We first show that $W\ll V$ implies $\overline W\subseteq V$. Let $q\notin V$. Every $y\in V$ has an open neighbourhood whose closure does not contain $q$. Finitely many of these neighbourhoods cover $W$, so $q\notin\overline W$. Now let $p\in S$. Since $S$ is the union of the open sets way below $S$, there is an open set $W\ll S$ with $p\in W$. We show that $K=\overline W$ is compact. Let $K$ be covered by open sets $V_i$. Every $y\in K$ lies in some $V_{i(y)}$ and has an open neighbourhood $W_y\ll V_{i(y)}$. The sets $W_y$, $y\in K$, and $S\setminus K$ cover $S$, so finitely many of the $W_y$ cover $W$, and the corresponding sets $V_{i(y)}\supseteq\overline{W_y}$ cover $K$. So $p$ has a compact neighbourhood.

\emph{Step 2.} Let $S$ be a nonempty second countable Hausdorff space. Then $\cO(S)$ has at least two elements and a countable join-dense subset, and Corollary~\ref{corF}(a) for $S$, including its last sentence, follows from Step~1 and Theorem~\ref{thmE}.

\emph{Step 3.} It remains to show: if $S$ is a Hausdorff space that is metrizable or locally compact, and $\cO(S)$ is isomorphic to $\Lat T$ for an operator $T$ on $\ell^2$, then $S$ is second countable. By Lemma~\ref{lem:network} there is a countable network $\mathcal A$ of $S$. If we choose a point in every nonempty set in $\mathcal A$, we obtain a countable dense subset of $S$. So $S$ is second countable if it is metrizable. For locally compact Hausdorff spaces it is known that a countable network gives a countable base \cite[Section~3.3]{Eng89}. Here is a short proof. For all $A,A'\in\mathcal A$ that are contained in disjoint open sets choose two such open sets. The countably many chosen sets generate a topology on $S$ that has a countable base, is coarser than the original topology and is a Hausdorff topology, because $\mathcal A$ is a network. If $V$ is an open set with compact closure, then the two topologies coincide on $\overline V$, so $V$ has a countable base. Every point of $S$ lies in a set $A\in\mathcal A$ that is contained in an open set with compact closure. So $S$ is the union of countably many open sets with countable bases, and $S$ is second countable.
\end{proof}

The lattices of closed subsets behave differently.

\begin{proposition}\label{prop:closed}
Let $S$ be a nonempty separable metrizable space and let $\cC(S)$ be the lattice of its closed subsets.
\begin{enumerate}[label=(\alph*)]
\item If $S$ is locally compact, then $\cC(S)$ is isomorphic to $\Lat T$ for an operator $T$ on $\ell^2$. If $S$ is not locally compact, then $\cC(S)$ has no representation on any reflexive Banach space.
\item If $S$ is completely metrizable, then $\cC(S)$ has a representation on a separable Banach space.
\item If $S$ is a Borel subset of a completely metrizable separable space and is not completely metrizable, for instance if $S=\Q$, then $\cC(S)$ has no representation on any Banach space.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The first statement is contained in Corollary~\ref{corD}(b). If $F\mapsto X_F$ is a representation of $\cC(S)$ on a reflexive space $X$, then $V\mapsto X_{S\setminus V}^\perp$ is a representation of $\cO(S)$ on $X^*$. Since $\cO(S)$ has a countable join-dense subset, it is continuous by Theorem~\ref{thmE}, and by Step~1 of the proof of Corollary~\ref{corF}(a) $S$ is locally compact.

(b) Let $d\le1$ be a complete metric that defines the topology of $S$, and let $M=S\cup\{0\}$ with a new point $0$ that has the distance $1$ from all points of $S$. Let $\operatorname{Lip}_0(M)$ be the real Banach space of all Lipschitz functions $\varphi:M\to\R$ with $\varphi(0)=0$, normed by the Lipschitz constant, and for $x\in S$ let $\delta_x\in\operatorname{Lip}_0(M)^*$ be the evaluation at $x$. The closed real span $X$ of all $\delta_x$ is the Lipschitz-free space over $M$. For a closed set $F\subseteq S$ let $X_F$ be the closed real span of the $\delta_x$ with $x\in F$. We have $\|\delta_x-\delta_y\|\le d(x,y)$. So $X$ is separable, and the closed span of spaces $X_{F_i}$ is $X_F$, where $F$ is the closure of $\bigcup_iF_i$. The intersection of spaces $X_{F_i}$ is $X_F$ with $F=\bigcap_iF_i$; this is a theorem of Aliaga and Perneck\'a \cite{AP20} for bounded complete metric spaces, and of Aliaga, Perneck\'a, Petitjean and Proch\'azka \cite[Theorem~2.1]{APPP20} for all complete metric spaces. If $x\in S\setminus F$, then the function $y\mapsto\dist(y,F\cup\{0\})$ belongs to $\operatorname{Lip}_0(M)$, vanishes on $F$ and not at $x$, so $\delta_x\notin X_F$. Hence $X_F\subseteq X_{F'}$ only if $F\subseteq F'$. The complexifications of the spaces $X_F$ form a representation of $\cC(S)$ on the complexification of $X$.

(c) By a theorem of Hurewicz, see \cite[Section~21.F]{Kec95}, there is a nonempty compact set $K$ without isolated points in the larger space such that $K\cap S$ is countable and dense in $K$. Then $K\cap S$ is a closed subset of $S$ and a countable metrizable space without isolated points, so it is homeomorphic to $\Q$. Since $\cC(K\cap S)=\{F\in\cC(S):F\subseteq K\}$, a representation of $\cC(S)$ would give one of $\cC(\Q)$.

Let $F\mapsto X_F$ be a representation of $\cC(\Q)$, and let $q_1,q_2,\dots$ be an enumeration of $\Q$. Choose $x_0\in X_{\{q_1\}}\setminus X_\emptyset$ and $0<\varepsilon<\dist(x_0,X_\emptyset)$, and put $F_0=\{q_1\}$ and $G_0=\Q$. Suppose that an open and closed set $G_{n-1}\subseteq\Q$, a finite set $F_{n-1}\subseteq G_{n-1}$ and $x_{n-1}\in X_{F_{n-1}}$ are given. Since $\Q$ has no isolated points, $F_{n-1}$ is contained in the closure of $G_{n-1}\setminus\{q_n\}$. So $x_{n-1}$ belongs to the closed span of the spaces $X_{\{q\}}$ with $q\in G_{n-1}\setminus\{q_n\}$, and there are a finite set $F_n\subseteq G_{n-1}\setminus\{q_n\}$ and $x_n\in X_{F_n}$ with $\|x_n-x_{n-1}\|<2^{-n}\varepsilon$. Let $G_n=G_{n-1}\setminus O_n$, where $O_n$ is an open and closed neighbourhood of $q_n$ that does not meet $F_n$. The limit $y$ of the sequence $(x_n)$ belongs to $X_{G_n}$ for all $n$, and $\bigcap_nG_n=\emptyset$. So $y\in X_\emptyset$ and $\|y-x_0\|\le\varepsilon$, a contradiction.
\end{proof}

So for a Borel subset $S\ne\emptyset$ of a completely metrizable separable space the lattice $\cC(S)$ has a representation on a Banach space if and only if $S$ is completely metrizable, and one on a reflexive Banach space if and only if $S$ is locally compact. For example, if $S$ is the set of irrational numbers, then $\cC(S)$ has a representation on a separable Banach space, but not on a reflexive one, and its dual has no representation on any Banach space.

The next proposition shows that in Corollary~\ref{corF}(a) it is not enough to assume that $S$ is a nonempty Hausdorff space, and that there is an operator $T$ on a separable Banach space such that $\Lat T$ is not isomorphic to the lattice of closed invariant subspaces of any operator on a Hilbert space.

\begin{proposition}\label{prop:fan}
\begin{enumerate}[label=(\alph*)]
\item There are a countable Hausdorff space $S$ that is not locally compact and a compact operator $T$ on $\ell^2$ such that $\Lat T$ is isomorphic to $\cO(S)$.
\item There is a compact operator $T$ on $c_0$ such that $\Lat T$ has no representation on any reflexive Banach space.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $Q$ be a countably infinite set and $\omega:Q\to(0,\infty)$. Let $Z$ be either the Hilbert space of all $g:Q\to\C$ with $\|g\|^2=\sum_q\omega(q)|g(q)|^2<\infty$, or the Banach space of all $g:Q\to\C$ such that $\{q:\omega(q)|g(q)|\ge\eta\}$ is finite for every $\eta>0$, with the norm $\|g\|=\sup_q\omega(q)|g(q)|$. So $Z$ is isometric to $\ell^2$ or to $c_0$. For $E\subseteq Q$ let $1_E$ be the characteristic function of $E$. Let $S=Q\cup\{p\}$ be the topological space in which the points of $Q$ are isolated and the open sets that contain $p$ are the sets $A\cup\{p\}$ with $A\subseteq Q$ and $1_{Q\setminus A}\in Z$. Since $Z$ contains the functions with finite support, $S$ is a Hausdorff space. Choose an injective map $m:Q\to(0,1)$ that belongs to $Z$ and for which $\{q:m(q)\ge\eta\}$ is finite for every $\eta>0$. We define a compact operator on $\C\oplus Z$ by
\[
T(t,g)=\bigl(0,\,m(g+t)\bigr),
\]
where $g+t$ is the function $q\mapsto g(q)+t$. For $A\subseteq Q$ let
\[
Z_A=\{(0,g):g=0\text{ on }Q\setminus A\},\qquad M_A=\{(t,g):g=-t\text{ on }Q\setminus A\}.
\]

\emph{Claim. $\Lat T$ consists of the spaces $Z_A$ for all $A\subseteq Q$ and $M_A$ for all $A$ with $1_{Q\setminus A}\in Z$, and $A\mapsto Z_A$, $A\cup\{p\}\mapsto M_A$ define an isomorphism of $\cO(S)$ onto $\Lat T$.} These spaces are closed, and $TM_A\subseteq Z_A\subseteq M_A$. Let $M\in\Lat T$. The set of all $g$ with $(0,g)\in M$ is a closed subspace of $Z$ that is invariant under the multiplication by $m$. The numbers $m(q)$ are isolated points of the spectrum $\{m(q):q\in Q\}\cup\{0\}$ of this operator, and the spectrum has a connected complement. So the Riesz projections $g\mapsto g(q)1_{\{q\}}$ are norm limits of polynomials in the operator. Since the functions with finite support are dense in $Z$, it follows that $M\cap(0\oplus Z)=Z_A$, where $A$ is the set of all $q$ with $(0,1_{\{q\}})\in M$. If $M\ne Z_A$, then $M=Z_A+\C(1,g)$ for some $g\in Z$. Then $T(1,g)=(0,m(g+1))\in Z_A$, so $g=-1$ on $Q\setminus A$. Hence $1_{Q\setminus A}\in Z$ and $M=M_A$. Each of the inclusions $Z_A\subseteq Z_B$, $Z_A\subseteq M_B$ and $M_A\subseteq M_B$ holds if and only if $A\subseteq B$, and $M_A\not\subseteq Z_B$. This proves the claim.

(a) Let $Q=\N$, $\omega(n)=1/n$ and $Z\cong\ell^2$. Then $1_E\in Z$ if and only if $\sum_{n\in E}1/n<\infty$. Suppose that $p$ has a compact neighbourhood $K$. There is an infinite set $E\subseteq K\cap\N$ with $\sum_{n\in E}1/n<\infty$. The set $S\setminus E$ is open and the points of $E$ are isolated, so $E$ is an infinite closed discrete subset of $K$, a contradiction.

(b) Let $Q=\N\times\N$, $\omega(n,j)=1/n$ and $Z\cong c_0$. Then $1_E\in Z$ if and only if $\{j:(n,j)\in E\}$ is finite for every $n$. (The space $S$ is known as the sequential fan.) Suppose that $V\mapsto X_V$ is a representation of $\cO(S)$ on a reflexive Banach space. Choose $x\in X_S\setminus X_Q$ and $0<\varepsilon<\dist(x,X_Q)$. For $G:\N\to\N$ and $k\in\N$ let
\[
V(G,k)=\{p\}\cup\{(n,j):n\le k\text{ or }j\ge G(n)\}.
\]
For fixed $G$ these open sets increase to $S$. Let $k_G$ be the least $k$ with $\dist(x,X_{V(G,k)})<\varepsilon$. We claim that there are $k<n$ for which the set $\{G(n):G:\N\to\N,\ k_G\le k\}$ is unbounded. Otherwise let $h_k(n)$ be an upper bound of this set, for $k<n$, and let $G(n)=1+\max_{k<n}h_k(n)$ for $n\ge2$ and $G(1)=1$. With $k=k_G$ and $n=k+1$ we get $G(n)\le h_k(n)<G(n)$, a contradiction.

Let $k<n$ be as in the claim. For every $i\in\N$ there is $G_i$ with $k_{G_i}\le k$ and $G_i(n)\ge i$, and there is $x_i\in X_{V(G_i,k)}$ with $\|x_i-x\|<\varepsilon$. The set $V(G_i,k)$ is contained in the open set $V_i=S\setminus\{(n,j):j<i\}$. The sets $V_i$ are decreasing, and $\bigcap_iV_i$ does not contain any point $(n,j)$, $j\in\N$. So the interior of $\bigcap_iV_i$ does not contain $p$ and is a subset of $Q$. A subsequence of $(x_i)$ converges weakly to some $y$. Closed subspaces are weakly closed, so $y$ belongs to all $X_{V_i}$ and hence to $X_Q$. But $\|y-x\|\le\varepsilon$, a contradiction.
\end{proof}

\subsection{Boolean algebras}\label{ss:boolean}

A complete Boolean algebra $B$ is called \emph{weakly distributive} if
\[
\inf_n\sup_ka_{n,k}=\sup_f\inf_n(a_{n,1}\vee\dots\vee a_{n,f(n)})
\]
for all $a_{n,k}\in B$, $n,k\in\N$, where $f$ runs through all maps $f:\N\to\N$. It is called a \emph{Maharam algebra} if there is a function $\nu:B\to[0,\infty)$ with $\nu(a)\le\nu(a\vee b)\le\nu(a)+\nu(b)$ for all $a,b\in B$, with $\nu(b)=0$ only for $b=0$, and with $\nu(b_n)\to0$ for every decreasing sequence $(b_n)$ with infimum $0$. If $\nu$ can be chosen additive on disjoint elements, $B$ is a \emph{measure algebra}. These notions and their history are surveyed in \cite{BJ06}.

\begin{theorem}\label{thm:boolean}
Let $B$ be a complete Boolean algebra that has a representation on a Banach space $X$. Then $B$ is weakly distributive. If $X$ is separable, then $B$ is a Maharam algebra.
\end{theorem}

\begin{proof}
For the first statement apply Lemma~\ref{lem:weakdist} to the increasing sequences $(a_{n,1}\vee\dots\vee a_{n,k})_k$.

Let $X$ be separable, and let $b'$ be the complement of $b\in B$. If $b\ne0$, then $X_b\cap X_{b'}=X_0$. Choose $x_b\in X_b\setminus X_0$ and let $\delta_b=\dist(x_b,X_{b'})$; so $\delta_b>0$. If $c\ne0$ and $b\wedge c=0$, then $c\le b'$, so $x_c\in X_{b'}$ and $\|x_b-x_c\|\ge\delta_b$. Let $\{z_m:m\in\N\}$ be dense in $X$. Then $B\setminus\{0\}$ is the union of the sets $\{b\ne0:\delta_b>\frac1n,\ \|x_b-z_m\|<\frac1{2n}\}$, $n,m\in\N$, and none of these sets contains two disjoint elements. In particular, $B$ satisfies the $\sigma$-finite chain condition of Horn and Tarski \cite{HT48}: $B\setminus\{0\}$ is a union of countably many sets none of which contains infinitely many pairwise disjoint elements. By a theorem of Todorcevic \cite{Tod04} a $\sigma$-complete Boolean algebra that is weakly distributive and satisfies this condition is a Maharam algebra.
\end{proof}

The separability of $X$ is needed in the second statement: if $J$ is an uncountable set, then the algebra of all subsets of $J$ has a representation on $\ell^2(J)$, but it has uncountably many pairwise disjoint nonzero elements and is not a Maharam algebra.

By the first statement of Theorem~\ref{thm:boolean}, the algebra of Borel subsets of $\R$ modulo meager sets has no representation on any Banach space, because it is not weakly distributive. To see this, let $q_1,q_2,\dots$ be an enumeration of $\Q$ and let $a_{n,k}$ be the class of the open set $\bigcup_{i\le k}(q_i-2^{-i-n},q_i+2^{-i-n})$. Then $\sup_ka_{n,k}=1$ for all $n$. On the other hand, $\inf_na_{n,f(n)}=0$ for every $f$, since the closures of the open sets that represent the $a_{n,f(n)}$ have an intersection of Lebesgue measure $0$, and a closed set of measure $0$ is nowhere dense. If $\mu$ is a finite Borel measure on $\R$ with compact support for which $L^2(\mu)$ has infinite dimension, then, as in the case of $L^2(0,1)$, the algebra of Borel sets modulo $\mu$-null sets is isomorphic to $\Lat T$ for the multiplication $T$ by the independent variable on $L^2(\mu)$. So every infinite countably generated measure algebra is isomorphic to $\Lat T$ for an operator $T$ on $\ell^2$.

Boolean algebras of subspaces have been studied before. Suppose that $X$ is separable, $X_0=0$ and $X_b+X_{b'}=X$ for all $b\in B$, and let $P_b$ be the projection onto $X_b$ along $X_{b'}$. Then $P_b$ maps $X_c$, the closed span of $X_{b\wedge c}$ and $X_{b'\wedge c}$, into $X_{b\wedge c}$. Hence $P_bP_c=P_{b\wedge c}$, and the projections $P_b$ form a complete Boolean algebra of projections in the sense of Bade. By \cite{Bad55}, $B$ is then a measure algebra. So if $B$ is a Maharam algebra but not a measure algebra, then in every representation of $B$ on a separable Banach space some of the sums $X_b+X_{b'}$ are not closed; to see this, apply the preceding argument to the subspaces $X_b/X_0$ of $X_1/X_0$. Representations of atomic Boolean algebras are studied in \cite{ALL91}. A set $\mathcal L$ of closed subspaces is called reflexive, in a sense that is not related to reflexive Banach spaces, if it contains every closed subspace that is invariant under all operators that leave the elements of $\mathcal L$ invariant. Atomic complete Boolean algebras of subspaces of a Hilbert space are reflexive \cite{Hal71}, but Conway \cite{Con73} found a complete Boolean algebra of subspaces that is not reflexive; as an ordered set it is isomorphic to $\Lat T$ for a multiplication operator $T$.

Talagrand \cite{Tal08} constructed a countably generated Maharam algebra that is not a measure algebra. We do not know whether such an algebra can have a representation on a separable Banach space. If one does not insist on local convexity, the answer is positive. Let $0<p<1$. A \emph{$p$-normed space} is a complex vector space with a function $\|\cdot\|$ that has the properties of a norm, except that the triangle inequality is replaced by $\|g+h\|^p\le\|g\|^p+\|h\|^p$; it carries the metric $\|g-h\|^p$. Representations on complete $p$-normed spaces are defined as for Banach spaces. Lemma~\ref{lem:weakdist} and Theorem~\ref{thm:boolean} remain valid for complete $p$-normed spaces; in the proofs one replaces the norm distance by this metric.

\begin{proposition}\label{prop:pnorm}
Let $0<p<1$. Every countably generated Maharam algebra has a representation on a separable complete $p$-normed space.
\end{proposition}

\begin{proof}
Let $B$ be such an algebra and $\nu$ as in the definition. If $b_1,b_2,\dots$ are pairwise disjoint, then $\nu(b_n)\le\nu(\sup_{m\ge n}b_m)\to0$. So $B$ satisfies the countable chain condition. Hence every supremum in $B$ is the supremum of a countable subfamily, and $B$ is generated by a countable set also as a $\sigma$-algebra. By the theorem of Loomis and Sikorski \cite{Loo47} we may assume that $B$ is the algebra of Borel subsets of $K=\{0,1\}^{\N}$ modulo the sets on which $\nu$ vanishes, where $\nu$ is regarded as a function on the Borel sets; we call these sets null sets. If Borel sets $A_n$ increase to $A$, then $\nu(A)\le\nu(A_n)+\nu(A\setminus A_n)$ shows that $\nu(A_n)\to\nu(A)$.

Let $r=p/(1-p)$. For Borel functions $g:K\to\C$, modulo functions that vanish outside a null set, let $\|g\|=\sup_{\lambda>0}\lambda\,\nu(\{|g|>\lambda\})^{1/r}$. Let $s=\|g\|$ and $t=\|h\|$ be finite and positive, $\lambda>0$ and $0<\theta<1$. Since $\{|g|+|h|>\lambda\}\subseteq\{|g|>\theta\lambda\}\cup\{|h|>(1-\theta)\lambda\}$, we have $\lambda^r\nu(\{|g|+|h|>\lambda\})\le(s/\theta)^r+(t/(1-\theta))^r$. For $\theta=s^p/(s^p+t^p)$ the right side is $(s^p+t^p)^{r/p}$. So $\|g+h\|^p\le\||g|+|h|\|^p\le\|g\|^p+\|h\|^p$, and the functions with $\|g\|<\infty$ form a $p$-normed space. It is complete: if $\sum_n\|g_n\|^p<\infty$ and $G=\sum_n|g_n|$, then $\|G\|^p\le\sum_n\|g_n\|^p$, because $\nu$ is continuous along increasing sequences. So $\sum_ng_n$ converges outside a null set, and the same estimate for the remainders shows that it converges in the $p$-normed space.

Let $X$ be the closure of the set of bounded functions. The characteristic functions $1_A$ of Borel sets $A$ satisfy $\|1_A-1_{A'}\|=\nu(A\mathbin\triangle A')^{1/r}$, and the Borel sets that can be approximated with respect to $\nu(A\mathbin\triangle A')$ by sets that are open and closed in $K$ form a $\sigma$-algebra. Since bounded Borel functions are uniform limits of simple functions and $\|g\|\le\sup|g|\,\nu(K)^{1/r}$, the space $X$ is separable. For $b\in B$ let $X_b$ be the set of all $g\in X$ that vanish outside $b$. Since $\|1_bg\|\le\|g\|$, we have $1_bX=X_b$, and $X_b$ is closed. Clearly $X_b\subseteq X_c$ if and only if $b\le c$, and the intersection of spaces $X_{b_i}$ is $X_{\inf_ib_i}$. Let $b=\sup_ib_i$. Then $b$ is the supremum of an increasing sequence of elements $c_n$, each of which is the supremum of finitely many $b_i$. If $g\in X_b$ is bounded, then $\|g-1_{c_n}g\|\le\sup|g|\,\nu(b\setminus c_n)^{1/r}\to0$, and $1_{c_n}g$ belongs to the span of the spaces $X_{b_i}$. Since $1_bX=X_b$, the bounded functions are dense in $X_b$. So $X_b$ is the closed span of the spaces $X_{b_i}$.
\end{proof}

\section{Questions}\label{sec:open}

\begin{question}\label{q:closed}
Let $\mathcal L$ be a set of closed subspaces of $\ell^2$ that contains the intersection and the closed span of each of its nonempty subsets, is closed in the strong operator topology and has at least two elements. Is $\mathcal L$, as an ordered set, isomorphic to $\Lat T$ for an operator $T$ on $\ell^2$?
\end{question}

For every operator $T$ on $\ell^2$ the lattice $\Lat T$ has these properties. By Theorem~\ref{thmB} the answer is positive if $\mathcal L$ is completely distributive, and by Theorem~\ref{thmE} it is positive if $\mathcal L$ is meet-continuous and has a countable join-dense subset; in these cases the condition on the topology is not needed. By Remark~\ref{rem:card}, applied to the subspaces $V\otimes\ell^2$ of $\C^3\otimes\ell^2$, it cannot be omitted in general. The cardinality argument of that remark does not apply to closed sets $\mathcal L$, since a separable metric space has only $2^{\aleph_0}$ closed subsets. A concrete example is the set of the subspaces $V\otimes\ell^2$ for which $V\subseteq\C^3$ is spanned by vectors in $\R^3$. It is compact in the strong operator topology. Is the lattice of subspaces of $\R^3$ isomorphic to $\Lat T$ for an operator $T$ on $\ell^2$?

\begin{question}
Let $X$ be a compact metrizable space with a closed partial order that is a lattice with at least two elements. Is there an operator $T$ on $\ell^2$ such that $\Lat T$, with the strong operator topology, is order isomorphic and homeomorphic to $X$?
\end{question}

Conversely, if $\Lat T$ is compact, it is a space of this kind. The answer is positive for the lattices in Theorem~\ref{thmA} with the Lawson topology, for their duals with the same topology and for the inverse limits in \cite{YR26}.

\begin{question}
If $N\subsetneq N'$ are adjacent in $\Lat T$, then the gap $N'\ominus N$ is one-dimensional or infinite-dimensional, and if it is one-dimensional, the compression of $T$ to it is a scalar, the eigenvalue of the gap. Which combinations of the dimensions of these gaps and of their eigenvalues occur if $\Lat T$ is an infinite continuous lattice?
\end{question}

For finite lattices this is answered in \cite{Tom26b}, and for the lattices of down-sets of countable ordered sets and quasinilpotent operators in \cite{Tom26}. The first open cases are the chains in Corollary~\ref{corC} that are not algebraic, and infinite algebraic chains with several eigenvalues.

\begin{question}
Which countable complete lattices are isomorphic to $\Lat T$ for an operator $T$ on $\ell^2$?
\end{question}

For meet-continuous lattices the answer is given by Corollary~\ref{corF}(b). The dual of the lattice of subgroups of $\mathbb Z$ is isomorphic to such a lattice $\Lat T$, although it is not meet-continuous. The lattice $L_0$ in the proof of Corollary~\ref{corF}(c) is not isomorphic to such a lattice, and neither is its dual, because $\Lat T^*$ is isomorphic to the dual of $\Lat T$.

\begin{question}
Is the lattice of closed subsets of the set of irrational numbers isomorphic to $\Lat T$ for a bounded operator $T$ on a separable Banach space?
\end{question}

By Proposition~\ref{prop:closed} it is isomorphic to a complete lattice of closed subspaces of a separable Banach space, but not to $\Lat T$ for an operator $T$ on a reflexive space.

\begin{question}
Is there a Maharam algebra that is not a measure algebra and is isomorphic to a complete lattice of closed subspaces of a separable Banach space? Is there one that is isomorphic to $\Lat T$ for an operator $T$ on $\ell^2$?
\end{question}

We also do not know whether a complete Boolean algebra that has a representation on a separable Banach space is always countably generated.

\begin{question}
Does Theorem~\ref{thmA} hold on $\ell^p$, $1\le p<\infty$, $p\ne2$, and on $c_0$? For algebraic lattices see \cite{LG26b}.
\end{question}

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full
responsibility for its content.

\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}